\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{aliascnt}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Semi-continuous spectral invariants, I: Foundations and spectral bounds for complements},
  pdfauthor={Yuan Gao},
  pdfsubject={Symplectic geometry},
  pdfkeywords={Floer cohomology, spectral invariants, Novikov field}
}
\usepackage[nameinlink,noabbrev]{cleveref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\newaliascnt{criterion}{theorem}
\newtheorem{criterion}[criterion]{Criterion}
\aliascntresetthe{criterion}
\crefname{criterion}{criterion}{criteria}
\Crefname{criterion}{Criterion}{Criteria}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\newaliascnt{hypothesis}{theorem}

\aliascntresetthe{hypothesis}
\crefname{hypothesis}{hypothesis}{hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\crefname{question}{question}{questions}
\Crefname{question}{Question}{Questions}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\Tel}{Tel}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\Ham}{Ham}
\DeclareMathOperator{\PSS}{PSS}
\DeclareMathOperator{\SH}{SH}
\DeclareMathOperator{\SC}{SC}
\DeclareMathOperator{\CF}{CF}
\DeclareMathOperator{\HF}{HF}
\DeclareMathOperator{\QH}{QH}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}
\newcommand{\kk}{\Bbbk}
\newcommand{\red}{\mathrm{red}}
\newcommand{\env}{\mathrm{env}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\cR}{\Lambda_{\ge0}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\wideTel}{\widehat{\Tel}}

\newcommand{\tr}{\ell}
\newcommand{\slim}{\varinjlim}

\numberwithin{equation}{section}

\title[Semi-continuous spectral invariants, I]{Semi-continuous spectral invariants, I:\newline Foundations and spectral bounds for complements}
\author{Yuan Gao}
\address{School of Mathematics, Nanjing University, Nanjing, Jiangsu Province 210093, China}
\email{yuangao@nju.edu.cn} \urladdr{}
\date{December 15, 2026}

\begin{document}
\begin{abstract}
Let $K$ be a compact subset of a closed symplectic manifold $M$.
We show that the spectral envelope of an ambient class equals the valuation of its restriction to $K$, both in full and in reduced relative symplectic cohomology.
The supremum $B_K$ over classes of trace one is finite exactly when reduced restriction is injective.
It equals the supremum of the positive unit selector over nonnegative autonomous Hamiltonians supported in $M\setminus K$.
The ambient spectral diameter of this complement is at most $2B_K$.

For the product of regular $q_i$-grids on two-tori of areas $A_i$, with $q_i\ge3$, both $B_K$ and the Hofer--Zehnder capacity defined using ambient contractibility equal $\sum_i A_i/q_i^2$.
The ambient group diameter is twice this sum.
In dimension at least four, the complements are connected and have full volume, yet their spectral diameters tend to zero as the grids are refined.
We also prove lower semicontinuity of $B_K$ for Hausdorff convergence, invariance under symplectic homeomorphisms, and a bound in terms of finitely many Reeb orbits for Liouville skeleta satisfying explicit index and vanishing hypotheses.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}
\label{sec:introduction}

How small can the ambient spectral diameter of a full-volume open set be?
On a product of two or more symplectic two-tori one can make this diameter arbitrarily small, even for connected open sets.
Volume preservation rules out displacing such a set.
We obtain the bound by studying the compact set left out of it.
The valuation of a restricted cohomology class controls a smooth spectral invariant of every Hamiltonian supported in the complement.

Let $(M^{2n},\omega)$
be closed and connected, let $\Lambda$ be the universal Novikov field
over a characteristic-zero field $\kk$, and let
$A=\QH^*(M;\Lambda)$ in the contractible sector. Write
$\tr(a)=\langle a,[M]\rangle$. For a compact set $K$, let $\chi_K$
be zero on $K$ and $+\infty$ elsewhere, and set
\begin{equation}\label{eq:intro-envelope}
 c^{\env}(a;F)=\sup_{H\in C^\infty(S^1\times M),\ H\le F}c(a;H),
 \qquad c_K(a)=c^{\env}(a;\chi_K).
\end{equation}
Here $F$ is lower semicontinuous and bounded below on $S^1\times M$.
We regard autonomous functions as independent of time.
Our cohomological
convention has $c(a;0)=\nu_A(a)$ and
$c(a*b;H\#G)\ge c(a;H)+c(b;G)$. Define
\[
 B_K=\sup_{\tr(a)=1}c_K(a)\in[0,+\infty].
\]
In $c(1;H)$ the class $1$ is the quantum unit. We write $\bar H_t=-H_t\circ\phi_H^t$ for the generator of the inverse path.
The restriction of an ambient class is its image under continuation to the supported complex, followed, in the reduced theory, by quotienting cycles by the closure of the boundaries.

\begin{theorem}[Trace and complement]\label{thm:intro-trace}
The number $B_K$ is finite if and only if ambient quantum cohomology
injects into reduced supported cohomology of $K$. When finite, it is
the logarithm of the operator norm of the trace on the normed ambient
image. For every smooth time-dependent Hamiltonian compactly supported
in $S^1\times(M\setminus K)$,
\[
 c(1;H),c(1;\bar H)\ge-B_K,\qquad
 \gamma_M(H):=-c(1;H)-c(1;\bar H)\le2B_K.
\]
Consequently the image of $\Ham_c(M\setminus K)$ has ambient group
spectral diameter at most $2B_K$. Moreover, for $K_j\searrow K$,
$B_K=\sup_jB_{K_j}$.
\end{theorem}

We prove these assertions in \cref{thm:trace-bound,thm:complement,thm:decreasing-B}.
The proof uses a bounded functional on the finite-dimensional ambient image.
Survival of the unit alone would give less information, while a filling bound for the entire supported complex would control more than we need.

The number $B_K$ has an equivalent smooth description which makes it
practical to compute. Put $c_M^+(G)=-c_M(1;\bar G)$ and $U=M\setminus K$.
\Cref{thm:one-sided} proves, even in infinite cases, that
\[
 B_K=\sup_{G\in C_c^\infty(S^1\times U),\ G\ge0}c_M^+(G)
     =\sup_{G\in C_c^\infty(U),\ G\ge0}[-c_M(1;-G)].
\]
Thus $B_K$ is the optimal one-sided selector bound. When the reduced
unit survives, it is also the supremum of the path spectral norms of
these nonnegative autonomous tests. This gives
$B_K\le\widetilde{\mathcal D}_\gamma(U;M)\le2B_K$; a group-level lower
bound additionally uses descent. We keep the ambient group diameter
$\mathcal D_\gamma$ distinct from this path supremum and from the
intrinsic diameter of an open Liouville manifold.

\subsection{Explicit grids and connected complements}

Give the $i$th unit two-torus area $A_i$, divide both coordinate circles into $q_i\ge3$
equal intervals, and let $K_i$ be the union of the resulting horizontal
and vertical grid circles. For $r\ge2$, put
\[
 M=\prod_{i=1}^r(\mathbb T^2,A_i\,dx_i\wedge dy_i),\qquad
 K=\prod_{i=1}^rK_i,\qquad U=M\setminus K.
\]
Then \cref{thm:connected-product-grid,thm:product-grid-capacity} give
\begin{equation}\label{eq:intro-grid-values}
 B_K=c_{HZ}^{\circ}(U;M)=\sum_{i=1}^r\frac{A_i}{q_i^2},\qquad
 \mathcal D_\gamma(U;M)=\widetilde{\mathcal D}_\gamma(U;M)
 =2\sum_{i=1}^r\frac{A_i}{q_i^2}.
\end{equation}
Here the capacity tests exclude fast periodic orbits contractible in the
ambient manifold and allow intermediate critical values. The set $K$
is a finite union of $r$-dimensional coordinate tori; its complement is
path-connected and has full symplectic volume. This complement contains
compact sets which cannot be displaced, so its exhaustion displacement
energy is infinite. Nevertheless its ambient spectral diameter becomes
arbitrarily small as the integers $q_i$ increase. The upper bound controls
all supported smooth time-dependent Hamiltonians, including those which
couple the factors. Split autonomous tests prove sharpness.

We first compute the bound on a torus of area $A$. Let
$P,Q\subset S^1$ be nonempty proper closed sets with complementary
gaps shorter than $1/2$. For
$K(P,Q)=(P\times S^1)\cup(S^1\times Q)$, let $\delta(P)$ and
$\delta(Q)$ be the supremal gap lengths. We prove
\[
 B_{K(P,Q)}=A\delta(P)\delta(Q).
\]
A maximum formula reduces the estimate to the largest complementary rectangle.
Positive and negative slow tests
in two distinct rectangles prove sharp two-sided bounds when two
largest areas agree, including the regular grid. For unequal areas we
give separate lower and upper bounds. For nonempty compact
sets in closed symplectically aspherical factors,
\[
 B^{M\times N}_{K\times L}=B^M_K+B^N_L.
\]
Cofinal split tests reduce this identity to the product formula for smooth spectral invariants.

The proof of the maximum formula must respect the choice of coefficients.
For nonnegative Hamiltonians we combine the local-to-global inequality of Buhovsky and Tanny \cite{BuhovskyTanny} with the Liouville contraction argument of Humili\`ere, Le Roux and Seyfaddini \cite{HLRS}.
This gives the required formula in characteristic zero.
Once we identify $B_K$ with a one-sided spectral capacity \cite{HLSReduction}, the numerical grid computations use only smooth spectral theory.
Mailhot's diameter criterion \cite[Theorem~A]{Mailhot}
concerns the intrinsic norm on a Liouville domain.
Here all distances are measured in $\Ham(M)$.

Finally, Hausdorff convergence of compact sets gives
$B_K\le\liminf B_{K_j}$, and uniform symplectic approximation of a
homeomorphism and its inverse gives $B_{h(K)}=B_K$. Thus the upper
bounds persist on continuous shears of these grids. The one-sided
capacity bound $c_{HZ}^{\circ}(U;M)\le B_{M\setminus U}$ yields
almost existence of ambient-contractible periodic trajectories in
compact regular energy families. Essential annuli in positive-genus
surfaces have infinite capacity and infinite ambient spectral diameter.

The final geometric criterion concerns a specified nondegenerate
Liouville domain in an aspherical ambient manifold whose skeleton is
SH-full. If periods are bounded in each stabilized ambient-capping
Reeb index, \cref{thm:finite-reeb-skeleton} bounds $B$ uniformly
under every negative Liouville contraction by a finite maximum of
absolute capping areas plus periods.
The proof follows the volume class through the accelerating Hamiltonians and uses full injectivity to prove the required reduced nonvanishing.
For the smooth divisors considered by Sun, his argument gives the explicit estimate $B_{L_Y}\le(10n+1)/k$ over rational ground coefficients (\cref{cor:sun-skeleton}).

\subsection{The foundational comparison}

Relative symplectic cohomology and its restriction maps are due to
Varolgunes \cite{VarolgunesMV}. Groman's reduced Floer theory
\cite{Groman} explains the role of boundary closures, and the coherent
operations of Abouzaid--Groman--Varolgunes \cite{AGV} provide the
chain-level input used here. Mak--Sun--Varolgunes \cite{MSV} relate
relative cohomology to heaviness and describe semicontinuous spectral
envelopes. We use these constructions with their precise filtration
and coefficient hypotheses.

For a complete filtered complex $C$, the valuation of a full class
$[z]$ is $\sigma_C([z])=\sup_b v(z+db)$. It is unchanged by passage
to reduced cohomology $\ker d/\overline{\im d}$. An infinite value
therefore detects reduced vanishing and need not mean full vanishing.
The integral complex $\SC_M(F;R)$ uses smooth Hamiltonians strictly
below $F$ and degreewise completion of their telescope, with
$R=\Lambda_{\ge0}$.

\begin{theorem}[Finite-stage strictness and ambient comparison]\label{thm:intro-comparison}
Let $T=\wideTel(C_i)$ be a completed telescope of complete filtered
complexes with contractive transition maps. If $x_i\in H(C_i)$ and
$x_j$ denotes its later image, then
\[
 \sigma_T(j_i x_i)=\sup_{j\ge i}\sigma_{C_j}(x_j).
\]
For the strict Floer complex and an ambient class $a$, this gives
\[
 c^{\env}(a;F)=\sigma_{\SC(F)}(r_Fa)
             =\sigma_{\SC(F)}(r_F^{\red}a).
\]
Also, $F_j\uparrow F$ implies
$c^{\env}(a;F)=\sup_jc^{\env}(a;F_j)$.
\end{theorem}

The proof of \cref{thm:telescope-strict} truncates a primitive that improves a fixed finite-stage cocycle.
Truncating a completed cocycle itself may destroy the cocycle equation.
This distinction matters for the extension problem in Part~II, where some supported classes fail to extend to any neighborhood \cite[Theorem~3.2]{PartII}.
For the ambient classes considered here, \cref{thm:floer-comparison,thm:envelope-monotone} identify the valuation and give continuity from below.
The integral complex uses strict minorants even though weak inequalities give the same numerical envelope over the field.

\subsection*{Acknowledgments and AI Declaration}
The author thanks Yuhan Sun for discussions on most of the questions considered in this paper and for explaining many of the technical aspects of spectral invariants.

ChatGPT drafted most of the text of this manuscript. The text was subsequently checked and revised under the author's direction.

\section{Coefficients and the filtered Floer input}
\label{sec:floer}

\subsection{Novikov coefficients and filtrations}

Fix a characteristic-zero field $\kk$. The universal Novikov field is
\[
 \Lambda=\left\{\sum_{j=0}^{\infty}a_jT^{\lambda_j}:a_j\in\kk,\ \lambda_j\in\R,\ \lambda_j\longrightarrow+\infty\right\},
\]
where exponents are locally finite below every real bound and repeated exponents are combined.
Finite sums are allowed.
Its valuation is $\nu(\lambda)=\min\{\lambda_j:a_j\ne0\}$, with $\nu(0)=+\infty$, and its norm is $|\lambda|=e^{-\nu(\lambda)}$.
The valuation ring is $\cR=\{\nu\ge0\}$.
Both are complete in the valuation topology.

A valued $\Lambda$-vector space is a vector space $C$ with a non-Archimedean norm, equivalently a function $v:C\to\R\cup\{+\infty\}$ satisfying
\[
 v(x)=+\infty\Longleftrightarrow x=0,\quad
 v(\lambda x)=\nu(\lambda)+v(x),\quad
 v(x+y)\ge\min\{v(x),v(y)\}.
\]
We use complete spaces.
A map has \emph{filtration loss at most $b$} if $v(fx)\ge v(x)-b$.
A map of loss zero is called contractive.
A filtered cochain complex has a contractive differential.
All completions and closures below are degreewise; parity-graded complexes can be treated in exactly the same way.

For an integral complex $C$ over $R=\cR$, we use a fixed complete lattice with filtration $F^AC=T^AC$ for $A\ge0$.
Its elements have nonnegative valuation.
Examples include finite free lattices and their completed direct sums.
Reduction at action $A$ means
\begin{equation}\label{eq:integral-truncation}
 C_A=C/T^AC.
\end{equation}
This is not the quotient of a $\Lambda$-vector space by the ideal $T^A\Lambda$, which would be zero. Whenever an integral action quotient is used, its lattice is part of the data.

\subsection{The smooth complex and quantitative coherent continuation}
\label{subsec:verified-analytic-input}

We use the contractible orbit sector and the cohomological $\mathbb Z/2$ grading.
A closed symplectic manifold requires no monotonicity or Chern-class assumption in the virtual construction used here.
For a nondegenerate smooth Hamiltonian $H$, let $\mathcal P_0(H)$ be its finite set of contractible one-periodic orbits and $o_\gamma$ its orientation line.
The integral energy-weighted complex has underlying module
\[
 \CF(H;R)=\bigoplus_{\gamma\in\mathcal P_0(H)}o_\gamma\otimes_{\kk}R,
 \qquad
 v\left(\sum_\gamma a_\gamma\gamma\right)=\min_\gamma\nu(a_\gamma).
\]
A choice of generators of the orientation lines is implicit only in this formula. Different such generators differ by nonzero ground-field scalars, which have valuation zero.

We use $\omega(X_H,\cdot)=dH$, $g=\omega(\cdot,J\cdot)$ and
\begin{equation}\label{eq:verified-floer-equation}
 J_{s,t}\partial_su=\partial_tu-X_{H_{s,t}}(u).
\end{equation}
For a cylinder from $\gamma_-$ to $\gamma_+$, including any sphere components in its relative class $B$, its topological energy is
\begin{equation}\label{eq:verified-energy}
 E_{\rm top}(B)=\omega(B)+\int_0^1H_+(t,\gamma_+(t))\,dt-\int_0^1H_-(t,\gamma_-(t))\,dt.
\end{equation}
On the cylinder component, integration and \eqref{eq:verified-floer-equation} give
\begin{align*}
 \int u^*\omega+\int\partial_s\bigl(H_{s,t}(u)\bigr)\,ds\,dt
 &=\int\omega(\partial_su,\partial_tu-X_{H_{s,t}})\,ds\,dt+\int(\partial_sH_{s,t})(u)\,ds\,dt\\
 &=\int|\partial_su|^2\,ds\,dt+\int(\partial_sH_{s,t})(u)\,ds\,dt.
\end{align*}
Each sphere contributes its nonnegative symplectic area. In particular
\begin{equation}\label{eq:verified-energy-lower}
 E_{\rm top}(B)\geq \int|\partial_su|^2\,ds\,dt+\int(\partial_sH_{s,t})(u)\,ds\,dt.
\end{equation}
The differential sends $\gamma_-$ to the sum of the $\gamma_+$ weighted by $T^{E_{\rm top}(B)}$ times the virtual signed count.
For the differential, $H_s=H$ and all exponents are nonnegative.
For a monotone continuation, $\partial_sH_s\geq0$ and the same conclusion holds.

The analytic input is the Floer functor of \cite[Proposition 3.3]{AGV}, together with the monotone cubical formulation in \cite[Section 3.2, Proposition 3.2.13 and Corollary 3.2.14]{VarolgunesMV}.
We fix the unary part of one coherent virtual Floer functor throughout: the monotone cubes, triangles and slits provide its Hamiltonian-family parameter spaces.
The former source uses virtual counts for arbitrary closed $M$ and characteristic-zero $\kk$; the latter gives compatible fillings of those parameter spaces.
The compactifications, coherent orientations and virtual boundary identities imply convergence of the Novikov sums, $d^2=0$, and the chain-map and higher-homotopy identities.
These are imported analytic results.
The estimates below follow from the displayed energy identity.
Cylinder operations preserve the free homotopy class, and a genus-zero operation whose inputs are contractible also has contractible output, so the indicated sector is closed under the operations used here.

For a possibly nonmonotone homotopy constant outside a bounded $s$-interval, put
\[
 L(H_s)=\int_{\mathbb R\times S^1}\max\{0,-\min_{x\in M}\partial_sH_{s,t}(x)\}\,ds\,dt.
\]
Every coefficient of its continuation map has valuation at least $-L(H_s)$, so the map over $\Lambda$ has loss at most $L(H_s)$.
For $H_s=(1-\beta(s))H_-+\beta(s)H_+$ with $\beta'\geq0$ and $\int\beta'=1$, the sharper signed estimate is
\begin{equation}\label{eq:verified-linear-continuation}
 v(\kappa x)\geq v(x)+\int_0^1\min_M(H_+-H_-)(t,\cdot)\,dt.
\end{equation}
For a compact parameter family the same proof uses the supremum of $L(H_s)$ over the parameter.
There is no derivative of the parameter in \eqref{eq:verified-energy-lower}: each parametrized solution solves the Floer equation at a fixed parameter.
In particular, a family all of whose paths are monotone gives a homotopy operator over $R$ and hence with zero loss.
Broken paths add their energies.
This proves the same assertion for the operations on faces used in the monotone cubes.
In the cubical convention of \cite{VarolgunesMV}, a face of dimension $r$ contributes an operator of degree $1-r$: edges are continuation maps, two-faces are degree $-1$ homotopies, and three-faces provide the next compatibility.

To compare with capped conventions, choose a cap $w_\gamma$ for each contractible orbit and set
\[
 a_H(\gamma,w_\gamma)=\int_{w_\gamma}\omega+\int_0^1H(t,\gamma(t))\,dt,
 \qquad e_{\gamma,w_\gamma}=T^{a_H(\gamma,w_\gamma)}\gamma.
\]
If $B$ joins the reference caps up to a sphere class $A$, then the differential in the $e$-basis has coefficient $T^{\omega(A)}$ times the signed count, and $v(e_{\gamma,w_\gamma})=a_H(\gamma,w_\gamma)$.
Recapping by $A$ multiplies this generator by $T^{\omega(A)}$; our capped grading is $|\gamma,w|=n+\mu_{\rm CZ}(\gamma,w)$, with the convention that a small Morse critical point has its Morse index.
Recapping changes this degree by $2c_1(A)$.
Thus parity is always defined, and the coefficient field has degree zero in an integral grading when $c_1(TM)|_{\pi_2(M)}=0$.
Groman's action in \cite[Sections 5.1 and 7.3]{Groman} is $-a_H$ and his ``valuation'' is $\log\|\cdot\|=-v$; thus his action-decreasing maps are our valuation-nondecreasing maps.
His capped coefficient ring includes a separate grading variable and should not be identified without this translation with the parity-graded energy-weighted model above.

\subsection{Smooth PSS and spectral normalization}

The virtual PSS construction identifies smooth Floer cohomology over $\Lambda$ with $A=\QH^*(M;\Lambda)$.
We use the energy-weighted form of \cite[Section 2.1, Proposition 2.4 and Theorem 2.5]{MSV}; continuation carries the same PSS class.
In this model
\begin{equation}\label{eq:smooth-selector}
 c(a;H)=\sup\{v(z):dz=0,\ [z]=\operatorname{PSS}_H(a)\},\qquad c(0;H)=+\infty.
\end{equation}
For degenerate smooth Hamiltonians the value is the uniform-continuity extension from nondegenerate ones. The capped-to-weighted change of basis above fixes the sign of every identity below.

We recall precisely the properties used. Let $\nu_A$ be the minimum coefficient valuation in a fixed $\kk$-basis of $H^*(M;\kk)$. The value is independent of the chosen such basis. Then
\begin{align}
 c(a;0)&=\nu_A(a),\label{eq:normalization}\\
 c(\lambda a;H)&=\nu(\lambda)+c(a;H),\label{eq:scalar}\\
 c(a;H+\eta(t))&=c(a;H)+\int_0^1\eta(t)\,dt,\label{eq:constant}\\
 c(a+b;H)&\ge\min\{c(a;H),c(b;H)\}.\label{eq:ultrametric}
\end{align}
For $a\ne0$ the Hamiltonian stability inequality is
\begin{equation}\label{eq:stability}
 \int_0^1\min_M(G_t-H_t)\,dt
 \le c(a;G)-c(a;H)
 \le\int_0^1\max_M(G_t-H_t)\,dt.
\end{equation}
For the Hamiltonian composition $H\#G$, generating $\phi_H^t\phi_G^t$, the product inequality is
\begin{equation}\label{eq:triangle}
 c(a*b;H\#G)\ge c(a;H)+c(b;G).
\end{equation}
We also use symplectic naturality and invariance under homotopies of normalized Hamiltonian paths with fixed endpoints.
All compositions here involve smooth Hamiltonians.

Let $\tr:A\to\Lambda$ denote $\tr(a)=\pair{a}{[M]}$. The pairing $\tr(a*b)$ is nondegenerate. Let $\pi_0:\Lambda\to\kk$ extract the coefficient of $T^0$ and put
\[
 \Pi(a,b)=\pi_0\tr(a*b).
\]
For $b\ne0$ spectral duality takes the form
\begin{equation}\label{eq:duality}
 c(b;H)=-\sup_{\Pi(a,b)\ne0}c(a;\bar H),\qquad
 \bar H(t,x)=-H(t,\phi_H^t(x)).
\end{equation}
This is \cite[Lemma 2.7]{MSV}. Notice that $\bar H=-H$ for an autonomous Hamiltonian, but not in general.

\subsection{Paths, support, and the ambient group metric}
\label{subsec:path-conventions}

We use
\[
 (H\#G)_t(x)=H_t(x)+G_t((\phi_H^t)^{-1}x),\qquad
 \bar H_t(x)=-H_t(\phi_H^t x).
\]
These generate $\phi_H^t\phi_G^t$ and $(\phi_H^t)^{-1}$, respectively.
For smooth paths on $[0,1]$ we may choose a nondecreasing smooth time
change $\rho$ with $\rho(0)=0$, $\rho(1)=1$, constant near the endpoints,
and replace $H$ by $\rho'(t)H_{\rho(t)}$. This produces a periodic smooth
Hamiltonian with sitting instants, preserving the path up to endpoint-fixed
homotopy and preserving its spatial support and spectral values. The
constant-shift integral is unchanged by this substitution. Compositions
can therefore always be read with this convention.

Normalized means $\int_M H_t\,\omega^n=0$ for each $t$. We use normalization
only when applying homotopy-invariance or descent theorems. Subtracting
the mean generally destroys support in $U$. The path expression
\[
 \gamma_M(H)=-c_M(1;H)-c_M(1;\bar H)
\]
is unchanged by adding a function of time because the two scalar shifts
cancel. Thus support-sensitive proofs use the original supported
generator.

Let $G_U$ be the image of $\Ham_c(U)$ in $\Ham(M)$, and let
$\gamma_M(\phi)=\inf_{\phi_H^1=\phi}\gamma_M(H)$ be the ambient group
spectral norm (equivalently the descended norm where descent holds).
Set
\[
 \mathcal D_\gamma(U;M)=\sup_{\phi\in G_U}\gamma_M(\phi),\qquad
 \widetilde{\mathcal D}_\gamma(U;M)
 =\sup_{H\in C_c^\infty(S^1\times U)}\gamma_M(H).
\]
The standard bi-invariant spectral metric is
$d_\gamma(\phi,\psi)=\gamma_M(\phi^{-1}\psi)$. Since $G_U$ is a group
containing the identity, its diameter for this restricted metric equals
$\mathcal D_\gamma(U;M)$. The infimum defining the group norm gives
$\mathcal D_\gamma\le\widetilde{\mathcal D}_\gamma$; the reverse inequality
requires a descent statement and is not used without one.

If $H$ and $G$ have compact support in $S^1\times U$, their flows fix
a common neighborhood of $M\setminus U$. A diffeomorphism fixing that
neighborhood cannot carry another point into it. Therefore $\bar H$
and $H\#G$ also have compact support in $S^1\times U$. This proves the
support assertions for inverse paths and composition used below. If
$H$ is autonomous, conservation of $H$ along its flow gives $\bar H=-H$.

\section{Semicontinuous Floer complexes}
\label{sec:semicontinuous-complexes}

\subsection{Strict smooth approximations}

Lower semicontinuity for an extended-valued function means that $\{F>a\}$ is open for every real $a$.
Equivalently, its finite sublevel sets are closed.
If $h$ is relatively lower semicontinuous on the compact set $S^1\times K$, extending it by $+\infty$ has closed finite sublevel sets in $S^1\times M$, and is therefore lower semicontinuous.

\begin{lemma}[Existence and strict cofinality]\label{lem:strict-approximation}
Every bounded-below lower semicontinuous $F$ on a compact smooth manifold $X$ admits smooth functions $H_i$ with
\[
 H_i<H_{i+1}<F,\qquad H_i(x)\longrightarrow F(x).
\]
When $X=S^1\times M$, they may all be chosen as nondegenerate Hamiltonians.
For every smooth $G<F$ there is $i$ with $G<H_i$ on $X$.
For every smooth $G\le F$ and $\epsilon>0$ there is $i$ with $G-\epsilon<H_i$.
\end{lemma}
\begin{proof}
After subtracting a lower bound suppose $F\ge0$, and fix a metric $d$ on $X$. Set
\[
 u_i(x)=\min\left\{i,\inf_{y\in X}\big(F(y)+i\,d(x,y)\big)\right\}.
\]
The infimum is $+\infty$ if $F\equiv+\infty$.
The $u_i$ are finite, $i$-Lipschitz and nondecreasing in $i$, with $u_i\le F$.
If $\lim_i u_i(x)<F(x)$, choose a finite $a$ strictly between these values.
For $i>a$ the truncation is inactive at $x$, so there is a $y_i$ with $F(y_i)+i\,d(x,y_i)<a$.
Then $d(x,y_i)\le a/i$ and lower semicontinuity gives $F(x)\le a$, a contradiction.
This also proves divergence at points where $F(x)=+\infty$.

Choose smooth $v_i$ with $\|v_i-u_i\|_\infty<2^{-i-4}$.
In the Hamiltonian setting choose an additional nondegenerate perturbation with the same bound.
Write the result as $\widetilde v_i$, so $|\widetilde v_i-u_i|<2^{-i-3}$, and put $H_i=\widetilde v_i-2^{-i}$.
Then $H_i<F$ and
\[
 H_{i+1}-H_i>
 2^{-i-1}-2^{-i-3}-2^{-i-4}>0.
\]
The construction converges to $F$, including at its infinite values.
Smooth uniform approximation follows from local smoothing and a finite partition of unity; density of nondegenerate Hamiltonians is the smooth Floer perturbation input.

For $G<F$, the increasing open sets $\{H_i>G\}$ cover compact $X$, so one of them is all of $X$.
Applying this to $G-\epsilon<F$ proves the last assertion.
In particular two strict approximations are mutually cofinal, whereas a minorant that touches $F$ may have to be lowered by $\epsilon$ first.
\end{proof}

\subsection{The integral complex of a lower semicontinuous Hamiltonian}
\label{subsec:strict-integral-construction}

For a bounded-below lower semicontinuous $F:S^1\times M\to\mathbb R\cup\{+\infty\}$, let $\mathcal H_{<F}$ consist of nondegenerate smooth Hamiltonians $H$ satisfying $H(t,x)<F(t,x)$ at every point, together with their auxiliary Floer data.
Comparisons are supplied by the monotone Floer constructions above.
A strict acceleration is a sequence $H_1<H_2<\cdots<F$ converging pointwise to $F$.
The existence of such sequences is established by the smooth-approximation argument.
If $G<F$ is smooth, the increasing open sets $\{H_i>G\}$ cover the compact manifold $S^1\times M$, so some $H_i$ dominates $G$ everywhere.
Thus every strict acceleration is cofinal among strict smooth minorants.
This is stronger than the $\varepsilon$-cofinality statement for a minorant merely satisfying $G\leq F$.

For a strict acceleration, form the algebraic telescope from the finite free $R$-complexes $C_i=\CF(H_i;R)$ and the monotone continuation maps. Write
\[
 A=\bigoplus_i C_i,\qquad T_{\rm alg}=A\oplus A[1],\qquad d_T(a,b)=(da+(s-1)b,-db),
\]
where $s|C_i=f_i:C_i\to C_{i+1}$. Define
\begin{equation}\label{eq:strict-sc-definition}
 \SC_{<}(F;R)=\widehat T_{\rm alg},\qquad \SC_{<}(F;\Lambda)=\SC_{<}(F;R)\otimes_R\Lambda.
\end{equation}
Completion is degreewise for the $T$-adic filtration.
The notation records the strict boundary convention.
For $F=\chi_K$ this is the integral relative symplectic cochain complex of \cite[Section 3.3]{VarolgunesMV}: its Hamiltonians are strictly negative on $K$.
The subscript may be suppressed once this convention has been fixed.
It cannot be suppressed while allowing a terminal Hamiltonian equal to a smooth $F$, since that changes the integral lattice.

\begin{lemma}[Completion of an integral homotopy equivalence]\label{lem:completion-integral-equivalence}
Let $P,Q$ be complexes of $R$-modules, with filtration $T^AP,T^AQ$.
Every $R$-linear map is filtration preserving.
If $f:P\to Q$ has an $R$-linear chain homotopy inverse with $R$-linear homotopies, then all these maps extend to the completions and still give a chain homotopy equivalence.
They descend to chain homotopy equivalences modulo $T^A$ for every $A>0$.
On standard complete lattices and their scalar extensions, the induced maps preserve full and reduced spectral valuations exactly.
\end{lemma}
\begin{proof}
For $x=T^Ay$, $f(x)=T^Af(y)$, so $f(T^AP)\subset T^AQ$.
The same argument applies to the inverse and homotopies.
They are uniformly continuous for the $T$-adic uniformity and extend to completions; the identities extend by continuity.
Reduction modulo $T^A$ preserves the identities.
For the spectral assertion, both the comparison and its inverse are contractive.
Applying the contractive-map inequality in each direction gives equality.
Homotopies identify the composites with the identities on full cohomology, and continuity implies the same statement after quotienting by closed boundaries.
Scalar extension retains the estimates, since multiplication by one power of $T$ moves any given vector into its complete integral lattice.
\end{proof}

The following imported algebraic statement is essential.
By \cite[Proposition 5.30]{AGV}, an acyclic degreewise free complex over the universal Novikov ring of a field is contractible, for either $\mathbb Z$ or $\mathbb Z/2$ grading.
The proposition imposes no boundedness or finite-rank condition.
It is applied below to algebraic telescopes and their mapping cones, which are direct sums of finite free modules.
It is not applied to their completed $c_0$ modules, which need not be algebraically free.
This gives the following useful specialization: a quasi-isomorphism between degreewise free algebraic $R$-complexes is an $R$-linear chain homotopy equivalence, because its mapping cone is acyclic and degreewise free.

\begin{theorem}[Full independence for strict semicontinuous complexes]\label{thm:strict-full-independence}
For every bounded-below lower semicontinuous $F$ as above, the strict construction \eqref{eq:strict-sc-definition} is independent of the acceleration, its continuation data and auxiliary Floer choices up to a zigzag of $R$-linear chain homotopy equivalences.
The comparisons, their inverses and their homotopies preserve the $T$-adic filtration.
They induce canonical comparisons on full cohomology and isometric comparisons on both full and reduced spectral valuations.
The action-quotient complexes are independent up to chain homotopy equivalence.
For $F\leq G$ there is a canonical morphism $\SC_{<}(F;R)\to \SC_{<}(G;R)$ in the $R$-linear chain homotopy category; these morphisms compose as required and induce the usual supported restrictions when $F=\chi_L$, $G=\chi_K$, $K\subset L$.
\end{theorem}
\begin{proof}
First suppose two strict accelerations satisfy $H_i\leq G_i$.
Fill the squares between the continuation rays by monotone two-cubes.
Their Floer counts give a map of rays and hence an $R$-linear map of algebraic telescopes by \cite[Lemma 2.1.9]{VarolgunesMV}.
Filling the corresponding three-dimensional slits proves uniqueness up to $R$-linear chain homotopy.
Filling triangles proves compatibility with composition, as in \cite[Corollary 3.2.14]{VarolgunesMV}.

Here is an explicit check of the first construction in the displayed telescope convention. If $\phi_i:C_i\to D_i$ and $h_i:C_i\to D_{i+1}[-1]$ satisfy
\[
 \phi_{i+1}f_i-g_i\phi_i=d_Dh_i+h_id_C,
\]
then
\[
 \Phi(a,b)=(\phi a+h b,\phi b)
\]
is a chain map; $h b$ is placed in the $(i+1)$st target summand.
Substitution in the telescope differential proves the identity.
All its entries are $R$-linear.
For two such maps, operators $k$ of degree $-1$ and $l$ of degree $-2$ satisfying
\[
 \phi-\psi=dk+kd,\qquad h_\phi-h_\psi=dl-ld+ks_C-s_Dk
\]
give the homotopy $K(a,b)=(ka+lb,-kb)$. These are exactly the next identities provided by the three-dimensional fillings. No unbounded sum occurs in the algebraic telescope.

If both accelerations converge to $F$, cofinality supplies increasing index sequences $n(i),m(i)$ such that
\[
 H_i\leq G_i<H_{n(i)}<G_{m(i)}.
\]
The resulting three comparison maps of rays have consecutive composites homotopic to weak compression maps.
A weak compression induces a quasi-isomorphism on the algebraic telescope by \cite[Proposition 2.2.4]{VarolgunesMV}.
Equivalently, the telescope has cohomology equal to the ordinary filtered colimit of the stage cohomologies, and passing to a cofinal subray leaves this colimit unchanged.
If $a,b,c$ are the induced cohomology maps and $ba,cb$ are isomorphisms, then $b$ is both surjective and injective; hence $a,b,c$ are isomorphisms.
Thus the original comparison is an algebraic quasi-isomorphism.

Its source, target and mapping cone are degreewise free over $R$.
Proposition 5.30 of \cite{AGV} therefore supplies an $R$-linear chain homotopy inverse.
Lemma~\ref{lem:completion-integral-equivalence} now proves every quantitative assertion after completion, including full cohomology.
For accelerations without a pointwise comparison, choose a strict acceleration dominating both term by term, or interleave cofinal subrays.
The same argument produces the required zigzag.

The cohomological comparisons are canonical: any two choices are dominated after reindexing by a common strict acceleration, and the monotone slits and triangles above identify their comparison maps.
If $F\leq G$, each Hamiltonian strictly below $F$ is strictly below $G$.
A cofinal acceleration of $G$ therefore dominates the chosen source ray after reindexing.
The same construction gives the asserted morphism, independent of reindexing and auxiliary data in the homotopy category.
Common refinements and the monotone triangles prove composition.
These arguments concern arbitrary smooth Hamiltonians below the two functions; no flow or orbit spectrum of $F$ or $G$ is used.
\end{proof}

\begin{remark}[Relation to Groman's theorem]\label{rem:groman-precise-scope}
Theorem~\ref{thm:strict-full-independence} is a closed-manifold specialization of the coherent integral continuation machinery, with a strict-minorant indexing category.
It does not follow merely by reinterpreting the phrase ``filtered quasi-isomorphism'' in \cite[Theorem 8.16]{Groman}.
Definition 8.15 there requires isomorphisms on the specified filtered homologies; Lemma 8.17 directly gives an isometry on reduced cohomology.
Moreover, the standing direct-transversality hypotheses in that paper are semimonotonicity or the Calabi--Yau condition.
The proof here instead uses the general characteristic-zero virtual input and the integral homotopy-equivalence upgrade before completion.
\end{remark}

\begin{example}[The infinite Hamiltonian and empty support]\label{ex:infinite-Hamiltonian}
For $F\equiv+\infty$ choose a nondegenerate $H$ and the acceleration $H_i=H+i$. Its continuation maps are $T\id$. Thus the shift $s$ on the telescope raises valuation by one and
\[
 (s-\id)^{-1}=-\sum_{m\ge0}s^m
\]
converges and is contractive. It commutes with the internal differential. The degree-$-1$ map
$h(a,b)=(0,(s-\id)^{-1}a)$ satisfies $d_Th+hd_T=\id$.
Consequently the full, reduced, and finite-action groups of $\SC(+\infty)$ vanish.
In particular $\SC_M(\varnothing)$ is contractible, and all its spectral values are $+\infty$.
\end{example}

\subsection{Smooth specialization over the field}
\label{subsec:strict-smooth-specialization}

For a smooth nondegenerate $H$, take $H_i=H-\varepsilon_i$, where $\varepsilon_i>0$ strictly decreases to zero.
The underlying complexes are all $C=\CF(H;R)$, and the continuation maps for these constant shifts can be taken to be $T^{\varepsilon_i-\varepsilon_{i+1}}\operatorname{id}$.
This follows either from the identical Floer equation and the change of topological energy, or from the identity cylinder in the coherent Floer functor.
On the field telescope define
\[
 P(a,b)=\sum_iT^{\varepsilon_i}a_i\in C\otimes_R\Lambda.
\]
The $c_0$ condition makes this sum converge.
The map is a chain map and is contractive.
Let $I_N(x)$ be the unshifted $N$th summand $T^{-\varepsilon_N}x$.
Then $PI_N=\operatorname{id}$ and $I_N$ has loss at most $\varepsilon_N$.

For completeness, an explicit homotopy proving $I_1P\simeq\operatorname{id}$ is as follows. On the direct-sum coordinate $a$, define
\[
 h(a)_i=T^{-\varepsilon_i}\sum_{k>i}T^{\varepsilon_k}a_k,
 \qquad \mathcal H(a,b)=(0,h(a)).
\]
Its coordinates tend to zero, and it has loss at most $\varepsilon_1$.
Writing $S=s-1$, direct telescoping gives $Sh=\operatorname{id}-I_1P$ and $hS=\operatorname{id}$.
Since $h$ commutes with the internal differential,
\[
 d_T\mathcal H+\mathcal H d_T=\operatorname{id}-I_1P.
\]
The maps $I_N$ induce the same inverse to $P$ on cohomology, since finite telescope relations identify them. Thus, for every class $x$,
\[
 \sigma_C(P_*x)\geq\sigma_{\SC_{<}(H)}(x)
 \geq\sigma_C(P_*x)-\varepsilon_N.
\]
Letting $N\to\infty$ proves a full and reduced isometry.
This does not identify the strict integral lattice with $\CF(H;R)$.
For a zero-dimensional one-generator test, the former computes the maximal ideal $\Lambda_{>0}$ and the latter computes $R$.

For degenerate smooth $H$, approximate $H$ uniformly by nondegenerate $H_j$.
The two-sided bounds in \cref{prop:bounded-F-comparison} show that the spectral values of the corresponding classes differ by at most $\|H-H_j\|_\infty$.
Passing to the limit recovers the usual smooth spectral normalization over the field.

\subsection{Corresponding arbitrary classes under bounded changes}

There are two identifications for a time-dependent constant shift, and they should be distinguished.
If $\eta:S^1\to\mathbb R$ is smooth, the rays $H_i$ and $H_i+\eta$ have identical orbit sets, differentials, and transition coefficients in the energy-weighted bases.
The identity in these bases is an isometry of complexes.
The continuation identification which preserves ambient PSS markings is instead
\[
 S_\eta=T^{\int_0^1\eta(t)\,dt}\id:
 \SC(F;\Lambda)\longrightarrow \SC(F+\eta;\Lambda).
\]
The Floer equation is unchanged, and its topological-energy shift is exactly $\int\eta$, which proves this formula. Consequently
\[
 \sigma_{F+\eta}((S_\eta)_*x)
 =\sigma_F(x)+\int_0^1\eta(t)\,dt
\]
for arbitrary full or reduced classes. It is an isomorphism over the field; no integral inverse is asserted when the shift has positive valuation.

\begin{proposition}[Bounded comparison for arbitrary classes]\label{prop:bounded-F-comparison}
Suppose $F,G$ are bounded-below lower semicontinuous Hamiltonians and $b,c\ge0$ satisfy
$F\le G+b$ and $G\le F+c$. There are mutually inverse continuation identifications over $\Lambda$ on full and reduced cohomology. For corresponding classes $x$ and $y$,
\[
 \sigma_F(x)-b\le\sigma_G(y)\le\sigma_F(x)+c.
\]
The comparisons are compatible with ambient markings. More generally, $F\le G+\eta(t)$ specifies a one-sided comparison with spectral change at least $-\int\eta$ when $\eta$ is smooth.
\end{proposition}
\begin{proof}
For the first inequality use the contractive ordered map $\SC(F)\to \SC(G+b)$ and then the inverse of $S_b$.
For the reverse direction use $\SC(G)\to \SC(F+c)$ followed by $S_c^{-1}$.
Natural continuation composition identifies the composite before reversing shifts with $\SC(F)\to \SC(F+b+c)$.
On the translated acceleration this last map is $T^{b+c}\id$, and the scalar factors cancel.
The other composite is treated in the same way.
Monotone coherence gives these identities on full cohomology.
The two maps have losses at most $b,c$, and the composite homotopies have loss at most $b+c$ after scalar reversal, so the identities also hold on reduced cohomology.
Applying the map inequality in both directions proves the claim.
The one-sided statement uses the same construction with $S_\eta$.
\end{proof}

These inequalities use order comparisons of extended-valued functions and do not subtract two infinite values.
They identify corresponding classes by specified continuation maps.
A class under an arbitrary support restriction, with no bounded comparison in the other direction, need not have a preimage.

\subsubsection*{Strict integral endpoints}

The integral object obtained from Hamiltonians strictly below a limiting function need not recover the integral lattice of that function when the limit is smooth.
Field-valued recovery and integral recovery are different assertions.
We use strict minorants for the semicontinuous construction throughout.
In particular, for compact supports every acceleration Hamiltonian is strictly negative on the support.
This is the convention in \cite[Section 3.3.1]{VarolgunesMV}; its computation of the whole ambient manifold is
\[
 \SH_M^*(M;R)=H^*(M;\kk)\otimes_{\kk}\Lambda_{>0},
 \qquad R=\Lambda_{\ge0},
\]
with the ground coefficients appropriate to the Floer construction; see \cite[Section 3.3.3, equation (3.3.3.3)]{VarolgunesMV}.
After extension to the field this becomes the usual ambient quantum-cohomology vector space.
We never replace this integral module by $H^*(M;\kk)\otimes R$.
The following calculation explains why the distinction is forced even without Floer theory.

\begin{example}[Strict and attained endpoints]\label{ex:strict-endpoint}
Let $a_i>0$ decrease strictly to zero. Consider the ray of degree-zero complexes $C_i=R$ with transition $f_i=T^{a_i-a_{i+1}}$. Its completed telescope has
\[
 H^{-1}=0,\qquad H^0=\mathfrak m:=\{\lambda\in\Lambda:\nu(\lambda)>0\}.
\]
Under this identification the quotient spectral valuation is $\nu$.
The constant ray with identity transitions instead has $H^0=R$.
These two $R$-modules are not isomorphic, although their scalar extensions are isometric copies of $\Lambda$.
\end{example}
\begin{proof}
In degrees $-1$ and zero the telescope is $c_0(R)\xrightarrow{s-\id}c_0(R)$. Define
\[
 p((x_i))=\sum_iT^{a_i}x_i.
\]
The series converges, and its valuation is strictly positive: finitely many initial terms have positive valuation and the tail valuations tend to infinity.
Every element of $\mathfrak m$ is $p(x)$ for an element supported at one sufficiently late index.
The identity $p(s-\id)=0$ is immediate.
If $p(x)=0$, the equation $(s-\id)b=x$ has the unique solution
\[
 b_i=-\sum_{k\le i}T^{a_k-a_i}x_k
     =\sum_{k>i}T^{a_k-a_i}x_k.
\]
The first expression proves $b_i\in R$; the second proves $v(b_i)\to\infty$. Hence $\ker p=\im(s-\id)$. The recurrence also shows that $s-\id$ is injective.

For $p(x)=\lambda$, contractivity gives $v(x)\le\nu(\lambda)$.
A representative at index $i$ has valuation $\nu(\lambda)-a_i$ whenever $a_i<\nu(\lambda)$, so the supremum is $\nu(\lambda)$.
For the constant ray the same proof uses $p(x)=\sum_i x_i$ and identifies the cokernel with $R$.
Finally $\mathfrak m$ is not principal: if a putative generator has valuation $r>0$, then $T^{r/2}\notin R\lambda$.
Thus it is not isomorphic to the cyclic module $R$.
The field-valued calculation permits representatives of negative valuation and gives $\Lambda$ in both cases.
\end{proof}

In the strict example the supremum for a nonzero class need not be attained.
Indeed $v(p(x))>v(x)$ for every nonzero $p(x)$: the minimum coordinate valuation is attained among finitely many indices, and every $a_i$ is positive.
This is a failure of attainment in an infinite complex with closed boundary image.
It is independent of nonclosed-range examples in Part II.

\section{Intrinsic spectral valuations and completed telescopes}
\label{sec:telescope}

\subsection{Full and reduced cohomology}

Let $C$ be a complete filtered complex over $\Lambda$, or a complete integral lattice over $\cR$.
Put $Z^q=\ker d^q$ and $B^q=\im d^{q-1}$.
The subspace $Z^q$ is closed, but $B^q$ need not be.
Since $d^2=0$ and $d$ is continuous, $\overline{B^q}\subset Z^q$.

\begin{definition}\label{def:intrinsic}
For $x=[z]\in H^q(C)$, its intrinsic spectral valuation is
\begin{equation}\label{eq:intrinsic}
 \sigma_C(x)=\sup_{b\in C^{q-1}}v(z+db).
\end{equation}
The same notation is used on $H^{\red,q}(C)=Z^q/\overline{B^q}$.
\end{definition}

\begin{proposition}\label{prop:reduced-norm}
The value \eqref{eq:intrinsic} is independent of the representative and equals minus the logarithm of the quotient seminorm. It is unchanged by passage to reduced cohomology. In particular,
\begin{equation}\label{eq:infinite-reduced}
 \sigma_C(x)=+\infty
 \quad\Longleftrightarrow\quad
 x\text{ maps to zero in }H^{\red,q}(C).
\end{equation}
Over $\Lambda$, reduced cohomology is a Banach space. If a chain map $f:C\to D$ has filtration loss at most $b$, then
\[
 \sigma_D(f_*x)\ge\sigma_C(x)-b.
\]
\end{proposition}
\begin{proof}
Replacing $z$ by $z+dc$ translates the set of primitives in \eqref{eq:intrinsic}.
The quotient seminorm is $\inf_b\|z+db\|$, and the distance to $B^q$ equals the distance to its closure.
This proves the assertions about the spectral value and \eqref{eq:infinite-reduced}.

For completeness, a Cauchy sequence in a quotient of a Banach space by a closed subspace has a subsequence whose successive differences have norm at most $2^{-m}$.
Choose lifts of these differences with norm at most $2^{1-m}$.
Their series converges in the original Banach space and gives a limit of the subsequence, hence of the original Cauchy sequence.
Apply this to the closed subspace $\overline{B^q}$ of the Banach space $Z^q$.
Finally, $f(z+dc)=fz+d(fc)$ and the filtration estimate imply the map inequality by taking a supremum.
\end{proof}

The use of reduced cohomology here follows \cite{Groman}.
In the supported setting the distinction is also essential in \cite[Section 3.3]{MSV}.
The fact that the entire reduced supported algebra can detect vanishing of the full supported algebra does not identify every individual full class with its reduced image.

\begin{proposition}[Scalar and comparison rules]\label{prop:intrinsic-rules}
The full and reduced spectral valuations satisfy
\[
 \sigma_C(x+y)\ge\min\{\sigma_C(x),\sigma_C(y)\},
 \qquad \sigma_C(0)=+\infty.
\]
Over $\Lambda$, $\sigma_C(\lambda x)=\nu(\lambda)+\sigma_C(x)$ for every $\lambda\ne0$. Over an integral lattice the general statement is only
\[
 \sigma_C(\lambda x)\ge\nu(\lambda)+\sigma_C(x)\qquad(\lambda\in R\setminus\{0\}).
\]
Equality holds for units. It also holds, for full cohomology in degree $q$, when the lattice is torsion-free, has $F^AC=T^AC$, and $\im d^{q-1}\cap\lambda C^q=\lambda\im d^{q-1}$.

Suppose chain maps $f:C\to D$ and $g:D\to C$ have losses at most $b$ and $c$, respectively, and $g_*f_*x=x$. Then
\[
 \sigma_C(x)-b\le \sigma_D(f_*x)\le\sigma_C(x)+c.
\]
This applies to full or reduced classes when the displayed cohomological identity holds there. In particular contractive homotopy inverse maps induce spectral isometries.
\end{proposition}
\begin{proof}
Choose representatives of the two classes above any respective finite levels below their suprema; their sum proves the ultrametric assertion.
Multiplication by $\lambda$ sends representatives of $x$ to representatives of $\lambda x$, giving the scalar inequality.
Over the field, or for a unit, division gives the reverse inequality.

For the saturation assertion, write $r=\nu(\lambda)$.
A representative $\lambda z+db$ of valuation greater than $r$ belongs to $\lambda C^q$.
Thus $db\in\lambda C^q$, and saturation writes $db=\lambda dc$ for an integral $c$.
Division gives the representative $z+dc$ of $x$ with valuation $v(\lambda z+db)-r$.
If $\sigma_C(\lambda x)>r$, apply this at every level strictly between $r$ and that supremum.
If $\sigma_C(\lambda x)\le r$, the scalar lower bound and nonnegativity of $\sigma_C(x)$ force equality with $r$ and $\sigma_C(x)=0$.
Finally the comparison inequalities follow by applying the map inequality of \cref{prop:reduced-norm} first to $f$ and then to $g$.
\end{proof}

The integral scalar inequality can be strict.
For the two-term complex $R\xrightarrow{T^r}R$, with $r>0$, the class of $1$ has spectral valuation zero, while multiplication by $T^r$ makes it zero and hence gives spectral valuation $+\infty$.
No field-like scalar identity on integral torsion classes is available.

\begin{proposition}[Extension of a bounded product]\label{prop:bounded-product}
Let $C,D,E$ be complete filtered field complexes. Suppose a bilinear map $\mu$ of degree zero is initially defined on dense subcomplexes, obeys the Leibniz identity, and satisfies
\[
 v_E(\mu(x,y))\ge v_C(x)+v_D(y)-b
\]
for a fixed finite $b$.
It extends uniquely to a continuous bilinear map on $C\times D$, gives products on full and reduced cohomology, and satisfies \eqref{eq:intrinsic-product}.
The same assertion holds on fixed integral lattices if the operation takes values in the integral target.
\end{proposition}
\begin{proof}
Convergent sequences $x_m,y_m$ are bounded. The identity
\[
 \mu(x_m,y_m)-\mu(x_n,y_n)
 =\mu(x_m-x_n,y_m)+\mu(x_n,y_m-y_n)
\]
and the assumed estimate show that the images form a Cauchy sequence and that the limit is independent of the approximations. Continuity preserves the Leibniz identity
$d\mu(x,y)=\mu(dx,y)+(-1)^{|x|}\mu(x,dy)$.
Products of cycles are cycles, and changing a cycle by a boundary changes the product by a boundary with the indicated sign.
If a cycle is a limit of boundaries, its product with a fixed cycle is a limit of boundaries, proving descent to reduction.
The spectral inequality follows by choosing representatives independently at arbitrary finite levels below their two suprema.
Every spectral value lies in $\mathbb R\cup\{+\infty\}$, so the sum is defined even for zero classes.
\end{proof}

\begin{definition}[Filling bound]\label{def:filling}
A filling bound $b\ge0$ in degree $q$ means that, for every nonzero $z\in B^q$ and every $\epsilon>0$, there exists $y\in C^{q-1}$ such that
\[
 dy=z,\qquad v(y)\ge v(z)-b-\epsilon.
\]
The infimum of all such $b$ is the boundary depth $\beta_q(C)$. For an integral complex the primitive is required to belong to the integral complex itself.
\end{definition}

\begin{lemma}[Finite filling bound implies closed range]\label{lem:closed-range}
If $\beta_q(C)<\infty$, then $B^q$ is closed. It is enough to have a bound in this one degree.
\end{lemma}
\begin{proof}
Let $z\in\overline{B^q}$.
Choose $z_m\in B^q$ with $v(z-z_m)\ge m$.
Choose one primitive of $z_1$.
For $m\ge1$, the boundary $z_{m+1}-z_m$ has valuation at least $m$, so it has a primitive $u_m$ with $v(u_m)\ge m-b-1$, for a fixed filling bound $b$.
The series of these primitives converges.
Its differential telescopes to $z$, proving that $z$ is a boundary.
\end{proof}

\subsection{The completed telescope}

Let
\[
 C_1\xrightarrow{f_1}C_2\xrightarrow{f_2}C_3\longrightarrow\cdots
\]
be complete filtered complexes and contractive chain maps.
Let $A=\bigoplus_{i\ge1}C_i$ with minimum valuation, and let $s:A\to A$ take the $i$th summand to the $(i+1)$st by $f_i$.
The algebraic telescope is
\begin{equation}\label{eq:telescope-differential}
 \Tel_{\mathrm{alg}}(C_i)=A\oplus A[1],\qquad
 d_T(a,b)=(da+(s-\id)b,-db).
\end{equation}
Here the label $\mathrm{alg}$ means the ordinary direct sum.
Its completion $T=\wideTel(C_i)$ is the corresponding $c_0$ direct sum: the valuations of the coordinates tend to $+\infty$.
The differential is contractive.
If the $C_i$ are standard lattices, extending this completed lattice to $\Lambda$ gives the same $c_0$ telescope over $\Lambda$.
Indeed a $c_0$ family has a common finite lower valuation bound and can therefore be multiplied into the integral lattice by a single power of $T$.

For $N\ge1$ let
\[
 T_N=\bigoplus_{i\le N}C_i\ \oplus\ \bigoplus_{i<N}C_i[1].
\]
It is a subcomplex. Write $f_{i,N}=f_{N-1}\cdots f_i$ and $f_{N,N}=\id$. The endpoint map is
\begin{equation}\label{eq:endpoint}
 p_N:T_N\longrightarrow C_N,\qquad
 p_N(a,b)=\sum_{i\le N}f_{i,N}(a_i).
\end{equation}
It is contractive. It is a chain map because the two contributions of each shifted $b_i$ cancel.

To check the completion explicitly, a family $(a_i,b_i)$ is permitted precisely when, for every real $A$, only finitely many coordinates have valuation less than $A$.
Such a family has a common finite lower valuation bound in the field case.
The shift $s$ is contractive and therefore continuous, as is the componentwise differential.
Since $ds=sd$,
\[
 d_T^2(a,b)=\big(d^2a+d(s-\id)b-(s-\id)db,d^2b\big)=0.
\]
For a standard integral lattice $C_i=c_0(I_i,R)$, division by $T^A$ preserves the $c_0$ condition.
Consequently $F^AC_i=T^AC_i$, and the same holds in the completed telescope.
Extending that lattice to $\Lambda$ yields the field telescope: each field-valued $c_0$ family has a lower bound and one scalar shifts the whole family into the lattice.
Conversely a single scalar multiple of an integral $c_0$ family is a field-valued $c_0$ family.
This proves the coefficient identification at the chain level for these lattices.
It makes no assertion about commuting cohomology or an arbitrary inverse limit with scalar extension.

\begin{proposition}[A completed telescope at finite action]\label{prop:cutoff-telescope}
For a ray of complete integral lattices with $F^AC_i=T^AC_i$ and contractive transition maps, there is a natural chain isomorphism
\[
 \wideTel(C_i)/T^A\wideTel(C_i)
 \cong \Tel_{\mathrm{alg}}(C_i/T^AC_i),\qquad A>0.
\]
It induces a natural isomorphism
\[
 H^q(\wideTel(C_i)/T^A)\cong
 \slim_i H^q(C_i/T^AC_i).
\]
Both classes and relations on the left are therefore represented by finite telescope data.
\end{proposition}
\begin{proof}
Modulo $F^A$, every $c_0$ family has only finitely many nonzero coordinates.
Conversely every finite family in the quotients lifts to a finite family in the lattices.
The kernel consists of coordinate families divisible by $T^A$; dividing by this single scalar leaves a $c_0$ family.
This proves the chain isomorphism.

For clarity, the finite telescope endpoint map $p_N$ is a chain homotopy equivalence with the last-summand inclusion $j_N$. Put
\[
 k_N(a,b)=(0,t),\qquad
 t_i=-\sum_{r\le i}f_{r,i}a_r\quad(1\le i<N).
\]
This has degree $-1$. Direct substitution in the differential gives
\[
 d_Tk_N+k_Nd_T=\id-j_Np_N,\qquad p_Nj_N=\id.
\]
Indeed the unshifted coordinates telescope to $a_i$ for $i<N$ and to $a_N-p_Na$ at $N$, while the shifted component is $b_i$.
Thus $H(T_N)\cong H(C_N)$, compatibly with the transition maps.
The algebraic telescope is the filtered union of the $T_N$.
A cycle and a primitive each have finite support, so taking cohomology commutes with this union.
Apply this reasoning to the quotient ray.
\end{proof}

At a fixed cutoff the cycle and boundary equations involve only finitely many coordinates.
A solution modulo $T^A$ need not solve the original equation.

\begin{theorem}[Finite-stage strictness]\label{thm:telescope-strict}
Let $x_i\in H^q(C_i)$ and let $x_j$ be its continuation to $H^q(C_j)$. Let $j_i:C_i\to T$ be the summand inclusion. Then
\begin{equation}\label{eq:telescope-strict}
 \sigma_T((j_i)_*x_i)=\sup_{j\ge i}\sigma_{C_j}(x_j).
\end{equation}
The same equality holds for the reduced image on the left. It holds over $\Lambda$ and for complete $\cR$-lattices.
\end{theorem}
\begin{proof}
The images of $x_i$ and $x_j$ in the telescope are cohomologous by a finite telescope primitive. The inclusion of $C_j$ is contractive. This proves that the left side is at least the right side.

For the opposite inequality, choose a cycle $z\in C_i$ representing $x_i$, and a finite real number $A$ strictly below the left side. There exists $b\in T^{q-1}$ such that
\[
 v(j_i z+d_Tb)>A.
\]
Choose a finite-support approximation $b'$ of $b$ with $v(b-b')>A$. Since $d_T$ is contractive,
\[
 w=j_i z+d_Tb'
\]
is a finite-support cycle of valuation greater than $A$.
Choose $N$ so that $z,b',w$ lie in $T_N$; shifted coordinates in $b'$ require including one additional endpoint if necessary.
By \eqref{eq:endpoint},
\[
 p_Nw=f_{i,N}z+d_{C_N}(p_Nb').
\]
Thus $p_Nw$ represents $x_N$, and its valuation is greater than $A$.
This proves $\sup_j\sigma_{C_j}(x_j)\ge A$.
Since $A$ was arbitrary, \eqref{eq:telescope-strict} follows.
Passage to reduced cohomology does not change the spectral value by \cref{prop:reduced-norm}.
\end{proof}

\begin{remark}\label{rem:strictness-limits}
The argument truncates a primitive whose boundary improves a fixed finite-stage cycle.
It does not truncate an arbitrary infinite-support cycle while preserving the cycle equation.
Consequently \cref{thm:telescope-strict} does not say that the cohomology of $T$ is an ordinary direct limit.
For instance, the field-valued constant-shift ray in \cref{ex:infinite-Hamiltonian} has nonzero ordinary stage colimit and contractible completed telescope, so these cohomologies need not agree.
The telescope and reduced-limit formalism are standard in \cite[Section 8]{Groman}; the explicit endpoint argument above records the precise strictness statement used here.
\end{remark}

\section{Semicontinuous envelopes}
\label{sec:envelopes}

Let $X=S^1\times M$.
A lower semicontinuous function $F:X\to\R\cup\{+\infty\}$ is understood to be bounded below and never to take the value $-\infty$.
Define $c^{\env}(a;F)$ by \eqref{eq:intro-envelope}.
It lies in $\R\cup\{+\infty\}$ for $a\ne0$, since a constant smooth minorant gives a finite lower bound.
The construction is a monotone envelope, not a claim that a discontinuous Hamiltonian has a periodic-orbit spectrum.

\begin{lemma}[Cofinality of a monotone approximation]\label{lem:cofinal-envelope}
Suppose $H_i$ are smooth, $H_i\le H_{i+1}$, and $H_i\uparrow F$ pointwise. For every smooth $G\le F$ and every $\epsilon>0$, some $H_i$ satisfies $H_i\ge G-\epsilon$ on $X$. Consequently
\begin{equation}\label{eq:envelope-sequence}
 c^{\env}(a;F)=\sup_i c(a;H_i).
\end{equation}
\end{lemma}
\begin{proof}
The increasing open sets $\{H_i>G-\epsilon\}$ cover $X$.
Compactness gives one index whose open set is all of $X$.
Monotonicity and the constant-shift rule yield $c(a;G)\le c(a;H_i)+\epsilon$.
Take the supremum over $G$ and then let $\epsilon\downarrow0$.
The reverse inequality follows from $H_i\le F$.
\end{proof}

The existence and cofinality of the acceleration used for the integral object were proved in \cref{lem:strict-approximation}.
For numerical envelopes, the weaker approximation in \cref{lem:cofinal-envelope} is sufficient.

\begin{theorem}[Formal properties]\label{thm:envelope-properties}
For nonzero ambient classes and bounded-below lower semicontinuous functions, the envelope has the following properties.
\begin{enumerate}
\item It agrees with $c(a;F)$ when $F$ is smooth. It is monotone in $F$.
\item It obeys the scalar and time-dependent constant-shift rules \eqref{eq:scalar}--\eqref{eq:constant}.
\item It is ultrametric in the class: $c^{\env}(a+b;F)\ge\min\{c^{\env}(a;F),c^{\env}(b;F)\}$.
\item If $F\le G+\eta(t)$ for a continuous function $\eta$, then
\[
 c^{\env}(a;F)\le c^{\env}(a;G)+\int_0^1\eta(t)\,dt.
\]
The reverse comparison gives the corresponding two-sided Lipschitz estimate whenever both values are finite.
\item The envelope is natural under symplectomorphisms, with the usual induced action on quantum cohomology.
\end{enumerate}
\end{theorem}
\begin{proof}
For a smooth $F$, monotonicity bounds all minorants by $c(a;F)$, and $F$ is itself a minorant.
The scalar rule commutes with a supremum.
For smooth time-dependent shifts, translation is a bijection of the sets of minorants; continuous shifts follow by uniform approximation.
For the ultrametric inequality choose one sequence $H_i\uparrow F$.
The two sequences $c(a;H_i)$ and $c(b;H_i)$ are increasing, and
\[
 \sup_i\min\{c(a;H_i),c(b;H_i)\}
 =\min\{\sup_i c(a;H_i),\sup_i c(b;H_i)\}.
\]
Apply \eqref{eq:ultrametric} at each stage.
The fourth assertion follows from monotonicity and the shift rule, using smooth upper approximations to $\eta$.
Naturality follows by pulling back every smooth minorant and using smooth naturality.
\end{proof}

\begin{theorem}[Continuity from below]\label{thm:envelope-monotone}
If $F_j\uparrow F$ are lower semicontinuous and bounded below, then
\[
 c^{\env}(a;F)=\sup_j c^{\env}(a;F_j).
\]
\end{theorem}
\begin{proof}
The inequality from right to left is monotonicity.
Let $G\le F$ be smooth and fix $\epsilon>0$.
The sets $\{F_j>G-\epsilon\}$ are increasing open sets covering $X$.
Thus $G-\epsilon\le F_j$ for some $j$, so
\[
 c(a;G)-\epsilon\le c^{\env}(a;F_j).
\]
Taking the supremum over $G$ and then $\epsilon\downarrow0$ proves the claim. This argument applies equally when the final value is infinite.
\end{proof}

\subsection{Functions on a compact support}

Let $K\subset M$ be compact and let $h:S^1\times K\to\R\cup\{+\infty\}$ be relatively lower semicontinuous and bounded below. Extend it by $+\infty$ off $S^1\times K$:
\[
 F_{K,h}(t,x)=
 \begin{cases}h(t,x),&x\in K,\\+\infty,&x\notin K.\end{cases}
\]
The function $F_{K,h}$ is lower semicontinuous because $K$ is closed. Define
\[
 c_K(a;h)=c^{\env}(a;F_{K,h}),\qquad c_K(a)=c_K(a;0).
\]
For $K\subset L$ and compatible restrictions of $h$, the inequality $F_{L,h}\le F_{K,h|K}$ implies
\[
 c_L(a;h)\le c_K(a;h|K).
\]
For a fixed $K$, bounded changes of $h$ satisfy the same Lipschitz estimate as in \cref{thm:envelope-properties}.

\begin{corollary}[Scalar continuity for decreasing supports]\label{cor:scalar-support-continuity}
If $K_1\supset K_2\supset\cdots$ are compact and $K=\bigcap_jK_j$, then
\begin{equation}\label{eq:scalar-support-limit}
 c_K(a)=\sup_j c_{K_j}(a).
\end{equation}
\end{corollary}
\begin{proof}
Pointwise, $\chi_{K_j}\uparrow\chi_K$. Apply \cref{thm:envelope-monotone}.
\end{proof}

\begin{remark}\label{rem:scalar-not-group}
Equation \eqref{eq:scalar-support-limit} concerns a fixed ambient class.
It does not assert that every class in $\SH_M(K)$ extends to a neighborhood.
An ambient class already has such an extension by restriction from $M$; the extension problem concerns the additional classes created by supported completion.
\end{remark}

\begin{lemma}[Autonomous support accelerations]\label{lem:flat-acceleration}
For every compact $K\subset M$ there are nonnegative smooth autonomous functions $G_m$ with $G_m\uparrow\chi_K$, each vanishing on a neighborhood of $K$ and having compact support in $M\setminus K$.
\end{lemma}
\begin{proof}
Choose countably many nonnegative smooth bumps supported in $M\setminus K$ whose positivity sets cover that open set.
Multiplying them by sufficiently small positive constants makes their sum converge in every $C^r$ norm.
The sum is a smooth function $\phi\ge0$ with zero set exactly $K$.
Let $\psi:[0,\infty)\to[0,1]$ be smooth and nondecreasing, zero on $[0,1]$ and one on $[2,\infty)$.
Set $G_m=m\psi(m\phi)$.
This sequence is nondecreasing, is zero near $K$, has support in the compact set $\{\phi\ge1/m\}\subset M\setminus K$, and diverges at every point outside $K$.
\end{proof}

\subsection{Filtered products}

For semicontinuous functions we formulate the product estimate at the level of complexes.
Suppose a chain map $C\otimes D\to E$ satisfies
\[
 v(\mu(x,y))\ge v(x)+v(y)-b,
\]
then its induced operation satisfies
\begin{equation}\label{eq:intrinsic-product}
 \sigma_E(\mu(\alpha,\beta))\ge\sigma_C(\alpha)+\sigma_D(\beta)-b.
\end{equation}
To prove this, choose representatives within an arbitrary $\epsilon$ of the two suprema, apply the chain bound, and let $\epsilon\downarrow0$.
If a spectral value is infinite, take representatives at an arbitrary finite level before passing to the limit.
The operation descends to reduced cohomology by continuity.
For a supported operation realized in such a filtered model, this gives an intrinsic inequality for arbitrary supported classes.
The ambient product inequality below needs only the smooth Hamiltonian product and the autonomous accelerations of \cref{lem:flat-acceleration}.

\subsection{Comparison with the semicontinuous envelope}

For $a\in A$, choose the PSS class $a_i\in H(\CF(H_i;\Lambda))$ at one acceleration stage.
Continuation carries it to the PSS class at every later stage, and the finite telescope relations identify their inclusions.
Define $r_F(a)$ as this full telescope class and $r_F^{\red}(a)$ as its reduction.
Strict comparison maps preserve this marking.
For $F=\chi_K$, it is the restriction of the ambient quantum-cohomology class.
We write $r_K$ for this full restriction and $r_K^{\red}$ for its reduction.

\begin{theorem}[Ambient--intrinsic comparison]\label{thm:floer-comparison}
For a bounded-below lower semicontinuous $F$ and every $a\in A$,
\begin{equation}\label{eq:ambient-intrinsic}
 c^{\env}(a;F)
 =\sigma_{\SC(F;\Lambda)}(r_F(a))
 =\sigma_{\SC(F;\Lambda)}(r_F^{\red}(a)).
\end{equation}
In particular, for every compact $K$,
\begin{equation}\label{eq:kernel-infinite}
 c_K(a)=+\infty\quad\Longleftrightarrow\quad r_K^{\red}(a)=0.
\end{equation}
\end{theorem}
\begin{proof}
Choose a nondegenerate monotone acceleration $H_i\uparrow F$ as constructed in \cref{lem:strict-approximation}.
Under PSS, $a$ gives compatible classes $a_i\in\HF(H_i;\Lambda)$, and \eqref{eq:smooth-selector} identifies their intrinsic valuations with $c(a;H_i)$.
Apply \cref{thm:telescope-strict} and then \cref{lem:cofinal-envelope}.
The reduced equality and \eqref{eq:kernel-infinite} follow from \cref{prop:reduced-norm}.
\end{proof}

\begin{corollary}[Smooth-to-supported comparison]\label{cor:comparison}
If $H|_{S^1\times K}\le0$, then
\[
 c(a;H)\le c_K(a)=\sigma_K(r_K^{\red}(a)).
\]
More generally, $H|_{S^1\times K}\le h$ implies $c(a;H)\le c_K(a;h)$.
\end{corollary}
\begin{proof}
Such an $H$ is a minorant in the definition of the relevant envelope.
\end{proof}

\subsection{Zero-loss products on supported cohomology}
\label{subsec:verified-supported-products}

For compact $K$, let $O_K$ be the operadic supported cochain model of \cite[Theorem 1.4]{AGV}, over $R$.
Its operations and its strict restrictions are $R$-linear.
Theorem 1.9 of that paper identifies the completed telescope model with $O_K$ by an $R$-linear chain homotopy equivalence when $\kk$ is a field.
This last qualification concerns the ground field, not passage from the Novikov ring to its fraction field.
The proof in Section 5.8 first constructs the comparison on degreewise free algebraic objects, applies Proposition 5.30, and then completes.
Consequently, the inverse and homotopies preserve $T^A$ as well.
Compatibility with restriction is by an $R$-linear prescribed homotopy.

Choose one point of the binary operation space.
It gives a degree-zero $R$-bilinear chain map $\mu_O:O_K\otimes_R O_K\to O_K$.
If $u:\SC_{<}(\chi_K;R)\to O_K$ and $v:O_K\to \SC_{<}(\chi_K;R)$ are homotopy inverses, the map
\[
 \mu_T=v\circ\mu_O\circ(u\otimes u)
\]
is a chain-level representative of the supported cohomological product.
It need not be strictly associative on the telescope; the induced product is associative, graded commutative and compatible with restriction by the operadic construction.
For $x\in T^A\SC$ and $y\in T^B\SC$, multilinearity gives $\mu_T(x,y)\in T^{A+B}\SC$.
The bilinear operation is continuous, and therefore extends to the complete field-valued complex and satisfies
\begin{equation}\label{eq:verified-supported-product}
 v(\mu_T(x,y))\geq v(x)+v(y),\qquad
 \sigma_K(\alpha\beta)\geq\sigma_K(\alpha)+\sigma_K(\beta).
\end{equation}
For real valuations, the first inequality follows by applying divisibility by $T^A,T^B$ for all $A<v(x)$ and $B<v(y)$ and taking suprema.
Scalar extension permits negative $A,B$ using a common scalar shift.
For the second inequality, choose cycle representatives arbitrarily close to the two suprema.
The case of an infinite spectral value follows by letting its chosen valuation tend to infinity.
Fixing one cycle, the product is a continuous chain map in the other argument; hence it maps closures of boundaries into closures of boundaries and descends to reduced cohomology.

The positive arities in \cite[Theorem~1.4]{AGV} give the product for $\chi_K$.
The unit over the field requires a separate construction.

\begin{proposition}[The ambient supported product]\label{prop:ambient-product}
For $a,b\in A$,
\[
 c_K(a*b)\ge c_K(a)+c_K(b).
\]
Consequently $\ker(r_K^{\red})$ is an ideal of $A$, and the norm on the ambient image is submultiplicative for its induced quotient-algebra structure.
\end{proposition}
\begin{proof}
Use a common autonomous acceleration $G_m$ from \cref{lem:flat-acceleration}. Since $G_m\#G_m=2G_m$ and $2G_m\le\chi_K$, the smooth product inequality gives
\[
 c_K(a*b)\ge c(a*b;2G_m)\ge c(a;G_m)+c(b;G_m).
\]
Both sequences on the right increase to their supported values.
Taking their supremum proves the inequality, including infinite values.
By \eqref{eq:kernel-infinite}, a class in the kernel has infinite supported value, and multiplying it by any nonzero $b$ still gives infinite value.
The kernel is therefore an ideal.
The product inequality becomes submultiplicativity after exponentiating its negative.
\end{proof}

For the unital field algebra and its ambient PSS map we use \cite[Theorems~2.19--2.20]{MSV}.
We can check the norm estimate directly for the product used with that unit.
In the raised construction of \cite[Sections~5.4--5.5]{TV}, the two inputs are at height $\epsilon>0$ and the output is at height $2\epsilon$.
The raised product is defined over $R$.
Thus it satisfies the sum estimate on full field cohomology by integral divisibility.
Indeed, shifting each cycle by a power of $T$ into its lattice gives integral classes, whose product has an integral representative.
Undo the shifts and take suprema over the input representatives.
By \cite[Lemma~5.9 and Remark~5.10]{TV}, the comparisons from height zero add $\epsilon$ to each input valuation and $2\epsilon$ to the output valuation.
These contributions cancel.
Hence the unital product also descends to the reduced quotient with zero loss, independently of any chain-level identification of the two product models.

\begin{corollary}[The supported unit]\label{cor:unit}
If $r_K^{\red}(1)\ne0$, then $c_K(1)=0$. Otherwise $c_K(1)=+\infty$.
\end{corollary}
\begin{proof}
The infinite case is \eqref{eq:kernel-infinite}.
In the finite case put $s=\sigma_K(r_K^{\red}(1))$.
Monotonicity from the zero Hamiltonian gives $s\ge0$.
Proposition \ref{prop:ambient-product}, applied to $1*1=1$, gives $s\ge2s$.
Hence $s=0$.
\end{proof}

As a vanishing check, a stably displaceable compact $K$ has $\SH_M^*(K;\Lambda)=0$ by \cite[Theorem 2.16(2)]{MSV}, attributed there to \cite[Theorem 1.2(3)]{TV}.
Its reduced field group is therefore zero and $c_K(a)=+\infty$ for every ambient class.
This check makes no assertion of integral acyclicity.
The injective restrictions in the grid computations below provide the opposite test: their reduced ambient unit survives and has value zero.

\section{The trace bound and ambient spectral diameter}
\label{sec:complements}

\subsection{A finite-dimensional dual norm}

Let $A=\QH^*(M;\Lambda)$.
We use the reduced restriction $r_K^{\red}:A\to\SH_M^{\red,*}(K;\Lambda)$ and set
\begin{equation}\label{eq:B-definition}
 B_K=\sup_{\tr(a)=1}\sigma_K(r_K^{\red}(a)).
\end{equation}
The top-degree class $[\vol]$ normalized by $\tr([\vol])=1$ satisfies $c_K([\vol])\ge c([\vol];0)=0$, so $B_K\in[0,+\infty]$.

\begin{lemma}\label{lem:trace-normalization}
One has
\begin{equation}\label{eq:B-pi}
 B_K=\sup_{\Pi(a,1)\ne0}\sigma_K(r_K^{\red}(a))
     =\sup_{\tr(a)=1}c_K(a).
\end{equation}
\end{lemma}
\begin{proof}
The last equality is \cref{thm:floer-comparison}.
A trace-one class has $\Pi(a,1)=1$, proving one inequality for the first equality.
Conversely, if $\Pi(a,1)\ne0$, then $\tr(a)\ne0$ and $\nu(\tr(a))\le0$.
Normalize $a'=a/\tr(a)$.
The scalar rule gives
\[
 \sigma_K(r_K^{\red}(a))=\nu(\tr(a))+\sigma_K(r_K^{\red}(a'))\le B_K.
\]
The valuation is not necessarily zero merely because its constant coefficient is nonzero; the inequality $\nu(\tr(a))\le0$ is the precise fact used.
\end{proof}

\begin{theorem}[Trace criterion]\label{thm:trace-bound}
The following conditions are equivalent.
\begin{enumerate}
\item $B_K<\infty$;
\item the map $r_K^{\red}:A\to\SH_M^{\red,*}(K;\Lambda)$ is injective;
\item every nonzero ambient class has finite supported spectral valuation.
\end{enumerate}
When these conditions hold, let $V_K=r_K^{\red}(A)$ with the induced norm. Then
\begin{equation}\label{eq:B-dual-norm}
 B_K=\log\|\tr\circ (r_K^{\red})^{-1}\|_{V_K^*}.
\end{equation}
\end{theorem}
\begin{proof}
Conditions (ii) and (iii) are equivalent by \eqref{eq:kernel-infinite}.
If $r_K^{\red}$ is injective, $V_K$ is a finite-dimensional normed $\Lambda$-vector space.
Every linear functional on such a space is bounded; a proof not requiring spherical completeness is given in \cref{lem:finite-dimensional-norm}.
Thus
\[
 |\tr(a)|\le C\|r_K^{\red}(a)\|_K.
\]
For trace-one $a$, this gives $\sigma_K(r_K^{\red}(a))\le\log C$. Taking the best constant, and normalizing every vector of nonzero trace to trace one, gives \eqref{eq:B-dual-norm}.

Suppose instead that $r_K^{\red}$ has a nonzero kernel.
This kernel is an ideal by \cref{prop:ambient-product}; thus the argument does not require a strict product on the normed telescope.
Choose $0\ne u\in\ker r_K^{\red}$.
Nondegeneracy of the Frobenius pairing gives $b\in A$ with $\tr(u*b)\ne0$.
The element
\[
 a=\frac{u*b}{\tr(u*b)}
\]
has trace one and belongs to the kernel. Hence its supported spectral value is infinite, and $B_K=\infty$. This proves (i)$\Rightarrow$(ii) and completes the proof.
\end{proof}

\begin{remark}\label{rem:no-full-injectivity}
Injectivity of full restriction would still leave the question of whether a nonzero class in its image can lie in the kernel of reduction.
The criterion tests reduced injectivity, and hence finiteness of $B_K$.
The ambient group diameter can be finite even when this test fails, as \cref{ex:bounded-group-noninjective} shows.
\end{remark}

\subsection{The complement estimate}

We use the path and group conventions of \cref{subsec:path-conventions}. The triangle inequality makes $\gamma_M(H)$ nonnegative, and time-dependent scalar shifts cancel from it.

\begin{theorem}[Spectral bound for the complement]\label{thm:complement}
Let $K\subset M$ be any compact set with injective reduced restriction. If $H$ is compactly supported in $S^1\times(M\setminus K)$, then
\begin{equation}\label{eq:complement-bound}
 c(1;H)\ge-B_K,\qquad c(1;\bar H)\ge-B_K,\qquad
 \gamma_M(H)\le2B_K.
\end{equation}
Consequently the image of $\Ham_c(M\setminus K)$ in $\Ham(M)$ has ambient spectral diameter at most $2B_K$.
\end{theorem}
\begin{proof}
Compact support away from $K$ means that $H$ vanishes on a neighborhood of $S^1\times K$.
Its flow fixes that neighborhood, so $\bar H$ also vanishes on $K$.
For every $a$ with $\Pi(a,1)\ne0$, \cref{cor:comparison,lem:trace-normalization} give
\[
 c(a;H)\le B_K,\qquad c(a;\bar H)\le B_K.
\]
Apply \eqref{eq:duality} to each inequality to obtain the first two bounds in \eqref{eq:complement-bound}.
Their sum proves the third.
A product or inverse of compactly supported Hamiltonian diffeomorphisms in the complement is again of this form, so the bound controls pairwise ambient spectral distances as well as distances from the identity.
\end{proof}

\begin{remark}
For an arbitrary $H$ with only $H|_K=0$, the inverse Hamiltonian need not vanish on $K$.
The support condition in \cref{thm:complement} is not replaced by that weaker condition.
For autonomous $G\ge0$ with $G|_K=0$, however, $\overline{mG}=-mG$.
The same argument gives $-B_K\le c(1;-mG)\le0$.
Dividing by $m$ proves the vanishing used in the superheaviness criterion in \cite[Section 2.2]{MSV}.
The unhomogenized estimate \eqref{eq:complement-bound} is the quantitative conclusion of interest here.
\end{remark}

\subsection{The volume class when the grading is integral}

Assume $c_1(TM)|_{\pi_2(M)}=0$ and use the degreewise $\Z$-graded Floer and supported complexes. The coefficient field then has degree zero.

\begin{proposition}\label{prop:volume}
In this setting,
\begin{equation}\label{eq:volume-bound}
 B_K=c_K([\vol])=\sigma_K(r_K^{\red}([\vol])).
\end{equation}
In particular, survival of the volume class in reduced supported cohomology implies \eqref{eq:complement-bound} with constant $2c_K([\vol])$.
\end{proposition}
\begin{proof}
For a smooth Hamiltonian, representatives and primitives split by integral degree.
It follows directly from the minimum valuation on this direct sum that the spectral value of a finite sum of homogeneous classes is the minimum of their spectral values.
A class of trace one has degree-$2n$ component exactly $[\vol]$, because $H^{2n}(M;\Lambda)=\Lambda[\vol]$.
Thus $c(a;H)\le c([\vol];H)$ whenever $\tr(a)=1$.
Apply a common acceleration and take suprema to get $c_K(a)\le c_K([\vol])$.
The reverse inequality in \eqref{eq:volume-bound} follows by choosing $a=[\vol]$.
The comparison with reduced cohomology is \cref{thm:floer-comparison}.
\end{proof}

The smooth degree argument is the one in \cite[Lemma 3.11]{MSV}; their reduced-volume criterion gives a qualitative superheaviness conclusion.
Formula \eqref{eq:volume-bound} identifies the finite number that controls the unhomogenized complement norm.
No analogous replacement by the volume class alone is asserted without the grading hypothesis.

\subsection{Decreasing compact sets}

\begin{theorem}[Uniform bounds at singular limits]\label{thm:decreasing-B}
For decreasing compact sets $K_j$ with intersection $K$,
\begin{equation}\label{eq:B-limit}
 B_K=\sup_j B_{K_j}.
\end{equation}
Thus $r_K^{\red}$ is injective precisely when the sequence $B_{K_j}$ is uniformly bounded.
If this holds, every Hamiltonian compactly supported outside $K$ has ambient spectral norm at most $2\sup_jB_{K_j}$.
\end{theorem}
\begin{proof}
Using \cref{lem:trace-normalization,cor:scalar-support-continuity},
\[
 B_K=\sup_{\tr(a)=1}\sup_j c_{K_j}(a)
     =\sup_j\sup_{\tr(a)=1}c_{K_j}(a)
     =\sup_jB_{K_j}.
\]
The remaining statements are \cref{thm:trace-bound,thm:complement}. No exchange of a cohomology group with a completion is used.
\end{proof}

It follows also that $K\subset L$ implies $B_K\ge B_L$, that $B_M=0$, and that $B_K$ is invariant under symplectomorphisms.
Individual finiteness of every $B_{K_j}$ is weaker than the uniform bound in \eqref{eq:B-limit}; a diverging sequence gives a noninjective reduced restriction at the limit.

\subsection{The optimal one-sided constant}
\label{subsec:one-sided}

Write $U=M\setminus K$ and define the smooth unit selector
\[
 c_M^+(G)=-c_M(1;\bar G).
\]
This notation always refers to a smooth Hamiltonian. In particular, for an
autonomous $G$ it is $-c_M(1;-G)$. The ground field is the same as the one
used to define $B_K$; when comparing coefficient systems we write
$B_K^{M,\kk}$ and $c_M^{+,\kk}$.

\begin{lemma}[Smooth exact trace normalization]\label{lem:smooth-trace}
For every smooth $G$,
\[
 \sup_{\tr(a)=1}c(a;G)=c_M^+(G).
\]
\end{lemma}
\begin{proof}
Apply smooth duality to $\bar G$, whose inverse is $G$. The resulting
supremum is over $\Pi(a,1)\ne0$. Trace-one classes belong to that set.
Conversely, if $\Pi(a,1)\ne0$, then $\nu(\tr(a))\le0$, and
$a'=a/\tr(a)$ has trace one. Thus
$c(a;G)=\nu(\tr(a))+c(a';G)\le c(a';G)$. Taking suprema proves the claim.
No assertion that $\nu(\tr(a))$ equals zero is needed.
\end{proof}

\begin{theorem}[One-sided description of the complement bound]\label{thm:one-sided}
For every compact $K\subset M$, with extended values allowed,
\begin{align}
 c_K(a)&=\sup_{\substack{G\in C_c^\infty(U)\\G\ge0}}c(a;G),
 \label{eq:flat-envelope}\\
 B_K&=\sup_{\substack{G\in C_c^\infty(S^1\times U)\\G\ge0}}c_M^+(G)
 =\sup_{\substack{G\in C_c^\infty(U)\\G\ge0}}[-c(1;-G)].
 \label{eq:one-sided}
\end{align}
\end{theorem}
\begin{proof}
Every function in the first supremum is at most $\chi_K$. Conversely,
the autonomous functions in \cref{lem:flat-acceleration} form a numerical
cofinal sequence by \cref{lem:cofinal-envelope}, including among
time-dependent smooth minorants of $\chi_K$. This proves
\eqref{eq:flat-envelope}. Interchanging two suprema, and then applying
\cref{lem:smooth-trace}, gives
\[
 B_K=\sup_{G\ge0,\,\supp G\Subset U}\sup_{\tr(a)=1}c(a;G)
 =\sup_{G\ge0,\,\supp G\Subset U}[-c(1;-G)]
\]
with autonomous $G$. No finiteness assumption is used in exchanging
suprema. These functions are a subclass of the time-dependent ones in
\eqref{eq:one-sided}. For every such time-dependent $G$, the inequality
$G\le\chi_K$ and \cref{lem:smooth-trace} give
$c_M^+(G)=\sup_{\tr(a)=1}c(a;G)\le B_K$. This proves the remaining equality.
\end{proof}

The same supremum results if we allow signed Hamiltonians.
Each has a nonnegative smooth majorant compactly supported in $U$, and \cref{lem:smooth-trace} implies monotonicity of $c_M^+$.
Thus the norm of the trace recovers the usual one-sided ambient spectral capacity, including for singular supports and infinite values.
See \cite[Section~1.1, following Theorem~4]{HLSReduction} for a formulation in terms of smooth or continuous unit selectors.

\begin{corollary}[Comparison with the supported path diameter]\label{thm:path-sandwich}
Suppose $r_K^{\red}(1)\ne0$. Then every smooth nonnegative Hamiltonian
$G$ compactly supported in $S^1\times U$ satisfies $c(1;G)=0$ and
$\gamma_M(G)=c_M^+(G)$. Consequently
\[
 B_K=\sup_{\substack{G\in C_c^\infty(U)\\G\ge0}}\gamma_M(G),
 \qquad
 B_K\le\widetilde{\mathcal D}_\gamma(U;M)\le2B_K.
\]
If the path spectral norm descends to the ambient group for these
generators, then also
$B_K\le\mathcal D_\gamma(U;M)\le2B_K$.
\end{corollary}
\begin{proof}
Monotonicity and \cref{cor:unit} give
$0=c(1;0)\le c(1;G)\le c_K(1)=0$.
Use \cref{thm:one-sided} for the lower bounds and
\cref{thm:complement} for the upper bounds; when $B_K=+\infty$ the latter
inequality is an extended-value statement. Descent is needed only for
transferring the lower test values to the group.
\end{proof}

For $K=M$, the only supported test is zero and $B_M=0$. For $K=\varnothing$,
positive constants are allowed, so the right side of \eqref{eq:one-sided}
is infinite, in agreement with the acyclic empty-support complex.

\section{Displacement calibrations on surfaces}
\label{sec:calibration}
\subsection{Displacement and summable disjoint complements}

For an open set $V\subset M$, let
\[
 e(V)=\sup_{C\Subset V}e(C,M),
\]
where $e(C,M)$ is the Hofer displacement energy of the compact set $C$ and $C\Subset V$ means compact containment.
This number can be infinite even when some smaller subsets are displaceable.
In our spectral sign convention, the standard displacement estimate is
\begin{equation}\label{eq:displacement-spectral}
 -c(1;F)\le e(V),\qquad \supp F\Subset S^1\times V;
\end{equation}
see \cite[Proposition 3.1 and Corollary 3.3]{UsherEnergy}.

\begin{proposition}[A calibration bound]\label{prop:disjoint-calibration}
Suppose
\[
 M\setminus K=\coprod_{j\ge1}V_j
\]
is a disjoint union of open sets and $\sum_je(V_j)<\infty$. Finite unions are included. Then
\begin{equation}\label{eq:sum-energy}
 B_K\le\sum_je(V_j),\qquad
 \gamma_M(H)\le2\sum_je(V_j)
\end{equation}
for every $H$ compactly supported outside $K$. In particular, reduced restriction is injective.
\end{proposition}
\begin{proof}
Choose $G_m$ as in \cref{lem:flat-acceleration}.
A compact subset of the disjoint open union lies in finitely many of the $V_j$, by compactness.
Consequently each $G_m$ is a finite sum of smooth Hamiltonians $G_{m,j}$ supported in the corresponding $V_j$.
The summands have disjoint supports, so their flows commute and their Hamiltonian composition is their sum.

By \eqref{eq:triangle} and \eqref{eq:displacement-spectral},
\[
 c(1;-G_m)\ge\sum_j c(1;-G_{m,j})\ge-\sum_j e(V_j).
\]
Since $G_m\#(-G_m)=0$, the product inequality with $a*1=a$ gives
\[
 c(a;G_m)\le\nu_A(a)-c(1;-G_m)
 \le\nu_A(a)+\sum_j e(V_j).
\]
If $\tr(a)=1$, then $\nu_A(a)\le0$.
Take the supremum over $m$, use \cref{lem:cofinal-envelope}, and then take the trace-one supremum.
This proves the first bound in \eqref{eq:sum-energy}; the second and injectivity follow from \cref{thm:trace-bound,thm:complement}.
\end{proof}

The individual displacement estimates can give a finite bound even when the whole complement is nondisplaceable.

\subsection{Cantor grids on the two-torus}

Write $\T=\R/\Z$ and put $\omega=\mathcal A\,dx\wedge dy$ on $\T^2$, where $\mathcal A>0$ is its area.

\begin{lemma}[A rectangular displacement]\label{lem:rectangle}
If $I,J\subset\T$ are open intervals of lengths $w,h<1/2$, then
\[
 e(I\times J)\le\mathcal Awh.
\]
\end{lemma}
\begin{proof}
Choose lifted coordinates in which $I=(0,w)$ and $J=(-h/2,h/2)$.
The closed horizontal translation tube $[0,2w]\times[-h/2,h/2]$ lies in a coordinate rectangle of the torus, because $2w<1$ and $h<1$.
For arbitrarily small $\epsilon>0$, choose a smooth cutoff supported in a slightly larger rectangle and equal to one on a neighborhood of this tube.
Multiply the linear Hamiltonian generating horizontal speed $w$ by this cutoff.
With $\omega(X_H,\cdot)=dH$, the required linear Hamiltonian is $\mathcal Awy$.

The flow on $I\times J$ is translation by $w$ in the $x$ direction throughout time $[0,1]$.
Its time-one image is disjoint from $I\times J$.
The Hamiltonian can be chosen with values between $-\mathcal Aw(h/2+\epsilon)$ and $\mathcal Aw(h/2+\epsilon)$, so its Hofer length is at most $\mathcal Aw(h+2\epsilon)$.
Let $\epsilon\downarrow0$.
This displaces every compact subset and proves the stated exhaustion-energy bound.
\end{proof}

\begin{theorem}[Singular grids with bounded complements]\label{thm:torus}
Let $P,Q\subset\T$ be closed, and suppose all components of $\T\setminus P$ and $\T\setminus Q$ have length less than $1/2$. Set
\[
 K=(P\times\T)\cup(\T\times Q).
\]
Then
\begin{equation}\label{eq:torus-bound}
 B_K\le\mathcal A(1-|P|)(1-|Q|).
\end{equation}
Reduced restriction from $\QH(\T^2;\Lambda)$ is injective, and the ambient spectral diameter of the complement is at most twice the right side.
If $P,Q$ are measure-zero Cantor sets, the complement is nondisplaceable and $e(\T^2\setminus K)=+\infty$.
\end{theorem}
\begin{proof}
Write the complementary intervals as $\T\setminus P=\coprod_i I_i$ and $\T\setminus Q=\coprod_j J_j$.
They form countable unions.
The complement of $K$ is the disjoint open union of the rectangles $I_i\times J_j$.
By \cref{lem:rectangle},
\[
 \sum_{i,j}e(I_i\times J_j)
 \le\mathcal A\sum_{i,j}|I_i||J_j|
 =\mathcal A(1-|P|)(1-|Q|).
\]
Apply \cref{prop:disjoint-calibration}.

For measure-zero $P,Q$, the complement has area $\mathcal A$, so it cannot be displaced from itself by an area-preserving diffeomorphism.
More strongly, a finite collection of compact subrectangles in the complement can be chosen with total area greater than $\mathcal A/2$.
That compact union is nondisplaceable by area preservation.
It follows that the exhaustion displacement energy of the entire complement is infinite.
Thus the finite estimate \eqref{eq:torus-bound} is not the single-open-set estimate $B_K\le e(M\setminus K)$.
\end{proof}

For example, take the image in $\T$ of the middle-thirds Cantor set for both $P$ and $Q$.
Its largest gap has length $1/3$.
The resulting compact set is nowhere dense, has infinitely many intersecting circle families, and is not a submanifold.
Thickened finite-stage Cantor approximations give decreasing compact neighborhoods of $K$ with uniform bound $\mathcal A$.
Equation \eqref{eq:B-limit} passes the same bound to the limiting support.
The smooth boundary of the approximating neighborhoods is irrelevant; it may be rounded without changing the argument by enlarging the neighborhoods and using monotonicity.

\section{Smooth coefficients, descent, and products}
\label{sec:smooth-products}

Throughout this section symplectic asphericity means
$\omega|_{\pi_2}=c_1|_{\pi_2}=0$. All factors use the same characteristic-zero
field $\kk$ and its universal Novikov field. We first explain the smooth
coefficient and product facts that are needed in taking singular limits.

\begin{lemma}[Coefficients in the aspherical smooth theory]
\label{lem:aspherical-coefficients}
For a closed symplectically aspherical manifold, the spectral number of a
nonzero ordinary cohomology class is unchanged by extending the ordinary
Floer complex from $\kk$ to the universal Novikov field, with the action
filtration and valuation combined in the usual way. The same holds for
extension of the ground field. In particular, the selectors of the unit
and volume class, and their ordinary smooth spectrality, can be computed
in the finite ordinary Floer complex over $\kk$.
\end{lemma}
\begin{proof}
First suppose the Hamiltonian is nondegenerate. Choose cappings of its
finitely many contractible orbits and undo the energy-weighted change of
basis. Asphericity makes the Floer differential and the PSS representative
of an ordinary class matrices and vectors over $\kk$; their action weights
remain real numbers. Let $z$ be this representative. If $z+db$ over
$\Lambda$ has valuation at least $s$, extract the coefficient of $T^0$
from every coefficient of $b$. The result $b_0$ satisfies
$z+db_0=(z+db)_0$. For every generator whose action weight is less than
$s$, the $T^0$ coefficient of $z+db$ is zero. Thus $z+db_0$ has action
filtration at least $s$ in the ordinary complex. The other inequality is
the inclusion of the ordinary complex. This proves equality of the
suprema, with either strict or weak cutoffs.

For a ground-field extension $\kk\subset\kk'$, use a $\kk$-linear map
$\kk'\to\kk$ taking $1$ to $1$, applied coefficientwise to the same finite
system; it commutes with the matrices over $\kk$ and preserves vanishing
of coordinates. No multiplicative projection is required. Degenerate
Hamiltonians follow by the smooth stability inequality. In particular,
for the unit and the volume class the characteristic-zero calculation
may be made over $\Q$ and then extended to $\kk$.
\end{proof}

\begin{lemma}[Descent in the aspherical case]\label{lem:aspherical-descent}
If $M$ is closed and symplectically aspherical, then
$\gamma_M(H)$ depends only on $\phi_H^1$. Consequently it equals the
ambient group norm defined as the infimum over generators. In particular,
this assertion holds on all the tori and products of tori considered here.
\end{lemma}
\begin{proof}
In the ordinary homological convention let $s(a,H)$ denote the positive
spectral invariant. The endpoint-shift theorem says that, if
$\phi_H^1=\phi_G^1$, one constant $C$ satisfies
$s(a,H)-s(a,G)=C$ for every nonzero ordinary homology class $a$.
This is stated for an arbitrary ground field in
\cite[Section~3.1, equation~(4)]{BHS}, following Schwarz's theorem.
For the convention dictionary put $H^\vee(t,x)=H(1-t,x)$.
The source uses $\omega(X_H,\cdot)=-dH$, so its path for $H^\vee$
is the reversed inverse of our path for $H$ and has endpoint
$(\phi_H^1)^{-1}$. Reversal of the inverse path and normalized path
invariance, with the equal integrated means restored, identify
$c_M^+(H)=s([M],H^\vee)$, as explained explicitly in
\eqref{eq:selector-dictionary}. Duality then identifies our quantity with
$s([M],H^\vee)-s([\mathrm{pt}],H^\vee)$. If $H,G$ have the same
endpoint in our convention, their transformed paths also have the same
endpoint in the source convention. The common shift therefore cancels.
Lemma~\ref{lem:aspherical-coefficients} shows that the same statement
holds for our universal-field invariants. Taking the infimum over all
paths with this endpoint leaves their common value unchanged. This
argument uses endpoint descent of a difference; it does not require an
individual normalized spectral number to descend.
\end{proof}

\begin{lemma}[The smooth split formula]\label{lem:smooth-split}
Let $M,N$ be closed symplectically aspherical manifolds. For smooth
Hamiltonians $H$ on $M$ and $F$ on $N$,
\begin{align}
 c_{M\times N}(1;H\oplus F)&=c_M(1;H)+c_N(1;F),\label{eq:unit-split}\\
 c^+_{M\times N}(H\oplus F)&=c^+_M(H)+c^+_N(F),\label{eq:plus-split}\\
 \gamma_{M\times N}(H\oplus F)&=\gamma_M(H)+\gamma_N(F).
 \label{eq:gamma-split}
\end{align}
Here $(H\oplus F)(t,x,y)=H(t,x)+F(t,y)$.
\end{lemma}
\begin{proof}
The smooth product formula is \cite[Theorem~5.1 and Section~5.4]{EP}.
We give the filtered argument in the present scope, including the scalar
extension. For nondegenerate $H,F$, split regular almost complex
structures identify the finite Floer complex with
\[
 C(H\oplus F)=C(H)\otimes_\Lambda C(F),\qquad
 d(x\otimes y)=dx\otimes y+(-1)^{|x|}x\otimes dy,
\]
and the action weight of a tensor generator is the sum of the weights.
A contractible product orbit is exactly a pair of contractible orbits.
The split linearized operators are direct sums. Regularity of the factor
operators gives regularity of their sum, and a rigid differential
trajectory has a nonconstant index-one trajectory in one factor and a
constant trajectory in the other. Coherent determinant-line orientations
give the displayed Koszul sign over $\kk$. There are no sphere bubbles.
Starting from small split Morse data and using split continuation proves
that PSS takes $a\otimes b$ to the tensor of the two PSS classes. This is
also the commuting PSS square in \cite[Section~5.4]{EP}.

To prove equality of the spectral values, consider a finite-dimensional space with valuation $\min_i(\nu(\lambda_i)+w_i)$.
It has an orthonormal basis after rescaling its
basis by real Novikov powers. For a nonzero vector of valuation zero,
choose a coordinate of valuation zero and make it equal to $1$.
Eliminating that coordinate is nonexpanding: both the multiple subtracted
and the remaining vector have valuation at least that of the original
vector. Repeating inside a subspace constructs an orthogonal basis of
that subspace and a nonexpanding projection onto a complementary
coordinate space. Apply this separately in each parity, first to $B=\im d$, then to $Z/B$, where
$Z=\ker d$. It gives an orthogonal decomposition
\[
 C=B\oplus E\oplus L,\qquad Z=B\oplus E,
\]
in which the quotient spectral valuation on cohomology is exactly the
valuation on $E$. The projection $C\to E$, regarded as a map to a complex
with zero differential, is a nonexpanding chain map. Do this in both
factors. The tensor projection onto $E_H\otimes E_F$ is nonexpanding and
sends any representative of the product class to the tensor of its two
$E$-representatives. The tensor representative itself attains the sum of
the two valuations. Therefore the product class has exactly this
valuation. All elimination uses finitely many pivots in a finite free
complex, not a splitting theorem for completed supported complexes.
Applying this to the unit proves \eqref{eq:unit-split}.

The split flow gives
$\overline{H\oplus F}=\bar H\oplus\bar F$. Thus the other two formulas
follow. Smooth approximation and stability remove nondegeneracy.
\end{proof}

\section{Maximum formulas and sharp surface bounds}\label{sec:sharp-surfaces}

The summed displacement estimate is useful without any locality theorem.  In
aspherical manifolds, a maximum formula gives a sharper answer for suitable
disconnected complements.  Throughout this section the ground field has
characteristic zero, and symplectic asphericity means
$\omega|_{\pi_2(M)}=c_1(TM)|_{\pi_2(M)}=0$.  Only the unweighted unit selector
is used.  We write
\[
 c_M^+(F)=-c_M(1;\bar F).
\]
There is a time-reversal in the dictionary with the cited sources: our
convention is $\omega(X_F,\cdot)=dF$, whereas both
\cite{BuhovskyTanny,HLRS} use $\omega(X_F,\cdot)=-dF$.
Set $F^\vee(t,x)=F(1-t,x)$.  If $c_{\mathrm{BT}}$ denotes the
fundamental-class homological selector of \cite{BuhovskyTanny}, then
\begin{equation}\label{eq:selector-dictionary}
 c_M^+(F)=c_{\mathrm{BT}}(F^\vee;[M]).
\end{equation}
Indeed $c_{\mathrm{BT}}(E;[M])=\rho(-E;1)$ in Usher's $+dH$
convention.  The Hamiltonian $-F^\vee$ generates the reversed path
$t\mapsto\phi_F^{1-t}(\phi_F^1)^{-1}$, homotopic relative to its
endpoints to the inverse path generated by $\bar F$.
Their integrated spatial means coincide: both are minus that of $F$.
Normalized path invariance and the constant-shift rule therefore give
$\rho(-F^\vee;1)=\rho(\bar F;1)=-c_M(1;\bar F)$.
This proves the dictionary over the fixed characteristic-zero field.
The same sign dictionary applies to the smooth selector of \cite{HLRS}
in its own coefficient field; it does not identify selectors in different
characteristics.  Time reversal commutes with sums, support,
nonnegativity and the Liouville contractions below.  For autonomous $F$,
$F^\vee=F$ and the formula is simply $c_M^+(F)=-c_M(1;-F)$.
In particular $c_M^+(F)$ is not generally $-c_M(1;F)$.
The scalar-extension argument in the smooth preliminaries identifies this
unweighted selector over the universal Novikov field with its ordinary
coefficient-field value.  In particular its spectrality concerns the ordinary
contractible action spectrum, without arbitrary Novikov translates.

\subsection{A coefficient-compatible positive maximum formula}

An embedded compact Liouville domain $D\subset M$ is called incompressible
here if $\pi_1(D)\to\pi_1(M)$ is injective.  Its Liouville vector field points
outward along the boundary.  This condition concerns $D$, not the inclusion
of its boundary.  Discs in a surface satisfy it.

\begin{lemma}[Liouville contraction]\label{lem:selector-contraction}
Let $D_1,\ldots,D_N$ be pairwise disjoint incompressible Liouville domains in
a closed symplectically aspherical manifold.  For smooth Hamiltonians
$F_i$ compactly supported in $S^1\times\operatorname{int}D_i$, let $\psi_{i,s}$
be the negative Liouville flow, for $s\le0$, and extend
\[
 F_{i,s}(t,x)=e^sF_i(t,\psi_{i,s}^{-1}(x))
 \quad(x\in\psi_{i,s}(D_i))
\]
by zero.  Then
\[
 c_M^+(F_{i,s})=e^sc_M^+(F_i),\qquad
 c_M^+\Big(\sum_iF_{i,s}\Big)=e^sc_M^+\Big(\sum_iF_i\Big).
\]
\end{lemma}
\begin{proof}
By \eqref{eq:selector-dictionary}, we may work with the fundamental-class
selector of $F_i^\vee$ in the $-dH$ convention.  The zero extensions are
smooth because the original supports are compact in the interiors.  The identity $\psi_{i,s}^*\omega=e^s\omega$ shows that the
Hamiltonian flows are conjugate by $\psi_{i,s}$ on each domain.  A nonconstant
orbit stays in that domain.  An ambient-contractible orbit there has a
capping in $D_i$, by incompressibility.  In the action
$\int_0^1F_i^\vee(t,x(t))dt-\int_D\omega$, both the Hamiltonian integral and
the capping area are multiplied by $e^s$.  Conversely the Liouville flow is
isotopic to the inclusion, so it preserves ambient contractibility.  Constant
orbits outside the domains have action zero.  Thus the action spectrum of
$\sum_iF_i^\vee$ is multiplied by $e^s$, just as for each summand.

For the sum $F=\sum_iF_i$, the continuous function
$s\mapsto e^{-s}c_M^+(\sum_iF_{i,s})$ consequently takes values in the fixed
action spectrum of $F^\vee$ in that convention.  That spectrum has measure zero and hence contains
no nontrivial interval.  The function is constant on the connected interval
$(-\infty,0]$.  Its value at zero proves the assertion.  The same proof
applies to an individual summand.  This is the contraction argument of
\cite[Section~3.2, equations (4)--(5)]{HLRS}; it uses spectrality and
continuity, and no count of Floer trajectories or change of coefficients.
\end{proof}

\begin{theorem}[Positive maximum formula]\label{thm:positive-max}
Under the hypotheses of \cref{lem:selector-contraction}, suppose in addition
that $F_i\ge0$.  Then
\begin{equation}\label{eq:positive-max}
 c_M^+\Big(\sum_{i=1}^NF_i\Big)=\max_i c_M^+(F_i).
\end{equation}
\end{theorem}
\begin{proof}
We use \cite[Theorem~3 and Section~2.2]{BuhovskyTanny}.  In its
fundamental-class specialization, that theorem says the following.  For
fixed domains $V_i$ with disjoint extensions by smooth exterior collars
$N_i$, there are positive numbers $w(N_i)$ such that nonnegative
Hamiltonians $E_i$ supported in $V_i$ satisfy the maximum inequality whenever
$c_M^+(E_i)<w(N_i)$ for every $i$.  The paper constructs its Floer complexes
over a field, with characteristic two listed only as an example; we apply
that stated theorem in characteristic zero.  Symplectic asphericity implies
its semipositivity assumption.

Fix a small negative number $-\delta$.  Each
$V_i=\operatorname{int}\psi_{i,-\delta}(D_i)$ has a smooth exterior Liouville
collar $N_i$ contained in $D_i$.  The closures of these extended domains are
pairwise disjoint.  They remain fixed in what follows.  For all sufficiently
negative $s$, the support of $F_{i,s}$ is compact in $V_i$, since
$\psi_{i,s}(D_i)\subset\psi_{i,-\delta}(D_i)$.  Moreover,
\[
 0\le c_M^+(F_{i,s})\le\int_0^1\max_MF_{i,s}(t,\cdot)\,dt
 =e^s\int_0^1\max_MF_i(t,\cdot)\,dt.
\]
The last expression tends to zero, whereas every $w(N_i)$ is fixed and
positive.  Buhovsky--Tanny therefore give
\[
 c_M^+\Big(\sum_iF_{i,s}\Big)\le\max_i c_M^+(F_{i,s}).
\]
Apply \cref{lem:selector-contraction} and divide by $e^s$.  The reverse
inequality follows from $F_i\le\sum_jF_j$ and monotonicity of the
fundamental-class selector.
\end{proof}

Theorems~2 and~45 of \cite{HLRS} also treat signed Hamiltonians using mod-two counts.
For our nonnegative tests the argument above works directly over the chosen characteristic-zero field.

\begin{theorem}[Components and the one-sided bound]\label{thm:component-maximum}
Let $M$ be closed and symplectically aspherical and $U=\coprod_{j\ge1}U_j$ a disjoint union of open subsets of $M$.
Suppose every compact subset of
$U_j$ is contained in the interior of an embedded incompressible Liouville
domain compactly contained in $U_j$.  Then, in extended values,
\begin{equation}\label{eq:component-maximum}
 B_{M\setminus U}=\sup_j B_{M\setminus U_j}.
\end{equation}
\end{theorem}
\begin{proof}
Let $G\ge0$ be a smooth autonomous Hamiltonian compactly supported in $U$.
The components form an open cover of its support, so finitely many cover
that support.  Its restriction $G_j$ to each of these components extends
smoothly by zero: the support stays a positive distance from the closed
complement of $U$, and near the boundary of any component the original
function vanishes.  Each resulting support is compact in its component.
Choose Liouville domains containing these finitely many supports.  They are
disjoint because they lie in different $U_j$.  By
\cref{thm:positive-max,thm:one-sided},
\[
 c_M^+(G)=\max_j c_M^+(G_j)\le\sup_j B_{M\setminus U_j}.
\]
Take the supremum over $G$.  The reverse inequality follows either from
support monotonicity or by extending the tests from one $U_j$ by zero.
Nothing requires the right side to be finite.  In particular the countable
statement uses only finitely many pieces for each test, not an infinite
Floer direct-sum decomposition.
\end{proof}

\subsection{Slow tests in rectangles}

Recall that an autonomous Hamiltonian on $M$ is \emph{slow} if every
nonconstant periodic orbit that is contractible in $M$ has period greater
than one.  The sharp slow-Hamiltonian computation is
\begin{equation}\label{eq:slow-computation-surface}
 c_M(1;H)=\min_MH,\qquad c_M^+(H)=\max_MH,\qquad
 \gamma_M(H)=\max_MH-\min_MH.
\end{equation}
Indeed, \cite[Proposition~4.1]{UsherEnergy} states
$\rho(H;1)=-\min H$ in its convention, and our $c_M(1;H)$ is
$-\rho(H;1)$.  Apply the proposition also to $-H=\bar H$.
The proposition requires neither a Morse assumption nor flatness.
These conditions occur in its intermediate Theorem~4.4; its Theorem~4.5
approximates every slow Hamiltonian uniformly by slow, flat Morse functions,
and continuity gives Proposition~4.1.  Its rational-coefficient computation
extends to the present unweighted unit by scalar extension.  In particular
functions with maximum plateaus and with extra critical values are allowed.

\begin{lemma}[Slow rectangular tests]\label{lem:slow-rectangle}
For an embedded rectangle $R=I\times J$ in
$(\T^2,\mathcal A\,dx\wedge dy)$ of area $a=\mathcal A|I||J|$, and every
$\varepsilon>0$, there exists a nonnegative slow smooth autonomous
$G\in C_c^\infty(R)$ with a nonempty open maximum plateau and
\[
 a-\varepsilon<\max G<a.
\]
Consequently $B_{\T^2\setminus R}\ge a$ and
$\mathcal D_\gamma(R;\T^2)\ge a$.
\end{lemma}
\begin{proof}
Choose a smooth strictly star-shaped rounded rectangle $D\Subset R$ of
area $a'>a-\varepsilon/2$.  Such domains can be obtained by shrinking the
rectangle and rounding its corners, or by taking large even-power
superellipses.  Write its polar boundary as $r=R(\theta)$ about an interior
center.  On $D\setminus\{0\}$ introduce the area and angular coordinates
\[
 s=\frac{a'r^2}{R(\theta)^2},\qquad
 \vartheta=\frac{\mathcal A}{2a'}\int_0^\theta R(u)^2\,du
 \quad\pmod1.
\]
Since $a'=\frac{\mathcal A}{2}\int_0^{2\pi}R(u)^2du$, a direct
calculation gives $\omega=ds\wedge d\vartheta$, with $0<s<a'$.
Choose a smooth function $0\le\rho<1$, zero near both endpoints of
$[0,a']$, whose integral is greater than $a'-\varepsilon/2$.  Set
\[
 h(s)=\int_s^{a'}\rho(u)\,du,\qquad G=h(s)\quad\hbox{on }D,
\]
and extend by zero.  The function is constant near the center, so the
singularity of the polar coordinates causes no loss of smoothness; it is
zero near $\partial D$.  The maximum has an open plateau.

At a noncritical level its orbits turn around the $\vartheta$-circle with
speed $|h'(s)|=\rho(s)<1$, and their least period is $1/\rho(s)>1$.
All remaining trajectories are constant.  Thus there are no nonconstant
periodic orbits of period at most one, even before imposing contractibility.
Formula \eqref{eq:slow-computation-surface} gives $c_M^+(G)=\gamma_M(G)=\max G$.
Now use \cref{thm:one-sided} for $B$ and
\cref{lem:aspherical-descent} for the group norm, and let $\varepsilon$ tend
to zero.
\end{proof}

Combining this construction with \cref{lem:rectangle} and the displacement
bound gives the exact single-rectangle constant
\begin{equation}\label{eq:rectangle-exact}
 B_{\T^2\setminus R}=\mathcal A|I||J|
 \qquad (|I|,|J|<1/2).
\end{equation}
The lower inequality has been obtained from actual slow Hamiltonians; a
lower displacement-energy bound would not imply it.

\subsection{Singular grids and their ambient diameters}

\begin{theorem}[The largest rectangle controls the grid]\label{thm:sharp-grid}
Let $P,Q$ be nonempty proper closed subsets of $\T$, all of whose
complementary gaps have length less than $1/2$.  Put
\[
 K=(P\times\T)\cup(\T\times Q),\quad U=\T^2\setminus K,
 \quad a_* =\mathcal A\,\delta(P)\delta(Q),
\]
where $\delta$ is the supremum of complementary gap lengths.  Then
\begin{equation}\label{eq:sharp-grid}
 B_K=a_*,\qquad
 a_*\le\mathcal D_\gamma(U;\T^2)\le2a_*.
\end{equation}
In particular every smooth time-dependent Hamiltonian compactly supported
in $S^1\times U$ satisfies $\gamma_M(H)\le2a_*$, and reduced ambient
restriction to $K$ is injective.
\end{theorem}
\begin{proof}
The complementary rectangles are $I\times J$, with $I$ a component of
$\T\setminus P$ and $J$ a component of $\T\setminus Q$.  Each rectangle is
exhausted by smooth rounded convex discs.  Such a disc is a Liouville
domain: the radial vector field divided by two is transverse outward to its
boundary and dilates the area form.  It is incompressible because its
fundamental group is trivial.  Hence \cref{thm:component-maximum} applies.
Using \eqref{eq:rectangle-exact},
\[
 B_K=\sup_{I,J}\mathcal A|I||J|=\mathcal A\delta(P)\delta(Q).
\]
The equality of the two suprema follows by choosing gaps independently
approaching their respective suprema.  The upper spectral bound and
injectivity follow from \cref{thm:intro-trace}.  The lower bound follows from
\cref{lem:slow-rectangle}, taking rectangles whose areas approach $a_*$.
\end{proof}

This computation applies equally to finite grids, Cantor grids and closed sets of positive measure.
For the circle image of the middle-thirds Cantor set in both directions, the largest rectangle gives $B_K=\mathcal A/9$.
Summing the displacement bounds gives only $B_K\le\mathcal A$.

If $P=\T$ or $Q=\T$, then $U=\varnothing$, $K=\T^2$ and $B_K=0$; both
diameters are zero.  These cases may be included by setting the supremum of
an empty family of gaps to zero.  Empty $P$ or $Q$, with $U\ne\varnothing$,
are outside the hypotheses: the complement contains an essential annulus
(or is the whole torus), and the annulus construction below gives an
unbounded constant.  The strict gap hypotheses in the theorem have only
been used for the stated rectangular displacement and are retained here.

\begin{proposition}[Two distinct components]\label{prop:two-cell-lower}
In the setting of \cref{thm:sharp-grid}, for any two distinct complementary
rectangles $R,S$,
\begin{equation}\label{eq:two-cell-lower}
 \mathcal D_\gamma(U;\T^2)\ge\operatorname{area}(R)+\operatorname{area}(S).
\end{equation}
\end{proposition}
\begin{proof}
Choose the slow nonnegative functions $G_R,G_S$ from
\cref{lem:slow-rectangle}, with heights tending to the respective areas.
Set $H=G_R-G_S$.  It is autonomous and its support is compact in $U$.
Because the supports are disjoint and both functions vanish on collars of
their boundaries, every nonconstant trajectory stays in one of the two
discs.  In the first it is a trajectory of $G_R$; in the second it is a
time-reversed trajectory of $G_S$.  Thus $H$ and $-H$ are slow and
$\bar H=-H$.  Their extrema are $\max H=\max G_R$ and
$\min H=-\max G_S$.  Formula \eqref{eq:slow-computation-surface} yields
\[
 \gamma_M(H)=\max G_R+\max G_S.
\]
The descent lemma identifies this with
$\gamma_M(\phi_H^1)$, so taking the heights to their limits proves the
group-norm inequality.
\end{proof}

\begin{theorem}[Exact regular-grid diameter]\label{thm:regular-grid-diameter}
For $q\ge3$, let $P_q=\{0,1/q,\ldots,(q-1)/q\}$ and
\[
 K_q=(P_q\times\T)\cup(\T\times P_q),\qquad U_q=\T^2\setminus K_q.
\]
Then
\begin{equation}\label{eq:regular-grid-exact}
 B_{K_q}=\frac{\mathcal A}{q^2},\qquad
 \mathcal D_\gamma(U_q;\T^2)
 =\widetilde{\mathcal D}_\gamma(U_q;\T^2)
 =\frac{2\mathcal A}{q^2}.
\end{equation}
\end{theorem}
\begin{proof}
Every gap has length $1/q<1/2$ and every rectangle has area
$\mathcal A/q^2$.  There are $q^2$ rectangles, hence at least two.  Theorem
\ref{thm:sharp-grid} gives the constant and the upper bound for every
supported path.  Proposition~\ref{prop:two-cell-lower} gives the reverse
group bound.  Finally group descent identifies the supported-path and
supported-group suprema.
\end{proof}

The same argument proves equality $\mathcal D_\gamma(U;\T^2)=2a_*$ whenever
two distinct complementary rectangles have the maximal area $a_*$.  For
unequal areas, the sum of the two largest areas gives a lower bound.
Both selectors could still depend on dynamics in the same component, so the proof leaves the exact diameter open in this case.

\section{Products and connected complements}
\label{sec:products-connected}
\begin{theorem}[Product supports]\label{thm:product-B}
Let $K\subset M$ and $L\subset N$ be nonempty compact sets in closed
symplectically aspherical manifolds. Then, in $[0,+\infty]$,
\begin{equation}\label{eq:product-B}
 B^{M\times N}_{K\times L}=B^M_K+B^N_L.
\end{equation}
In particular $B^{M\times N}_{K\times N}=B^M_K$. For the cross
$S=(K\times N)\cup(M\times L)$ one instead has
$B_S^{M\times N}\le\min(B_K^M,B_L^N)$.
\end{theorem}
\begin{proof}
Choose the nonnegative autonomous approximations $G_m,F_m$ of
Lemma~\ref{lem:flat-acceleration}. Their split sums $S_m=G_m\oplus F_m$
vanish near $K\times L$ and increase pointwise to $\chi_{K\times L}$.
They are also cofinal for the nonnegative compactly supported tests in
Theorem~\ref{thm:one-sided}: if such a test $Q$ is supported in a compact
set $C$ disjoint from $K\times L$, the increasing functions $S_m$ tend to
infinity on $C$. The increasing open sets $\{S_m>\max Q\}$ cover $C$,
so compactness gives $Q\le S_m$ for one $m$. Outside $C$ this follows
from nonnegativity. Hence
\[
 B_{K\times L}=\sup_m c^+(G_m\oplus F_m)
 =\sup_m\bigl(c^+(G_m)+c^+(F_m)\bigr)=B_K+B_L.
\]
Both sequences on the right are increasing and nonnegative, so the last
equality includes infinite values. The same reasoning shows directly
that the split sequence suffices for the numerical envelope; it does not
assert a K\"unneth theorem for completed supported cohomology.
The complement of $N$ is empty, so $B_N=0$ by
Theorem~\ref{thm:one-sided}. This proves stabilization. Finally, $S$
contains both $K\times N$ and $M\times L$; support monotonicity proves
the two bounds for the cross.
\end{proof}

Only the tests used to compute $B_{K\times L}$ split.
By \cref{thm:complement}, the resulting bound holds for all smooth time-dependent Hamiltonians supported in the complement, including those coupling the factors.

\begin{theorem}[Connected full-volume complements with exact diameter]
\label{thm:connected-product-grid}
Let $r\ge2$ and
\[
 (M,\omega)=\prod_{i=1}^r(\T^2,A_i\,dx_i\wedge dy_i),\quad
 q_i\ge3,\quad a_i=A_i/q_i^2.
\]
In the $i$th factor let
$K_i=(P_{q_i}\times S^1)\cup(S^1\times P_{q_i})$, where
$P_q=\{0,1/q,\ldots,(q-1)/q\}$. Set $K=\prod_iK_i$ and $U=M\setminus K$.
Then
\begin{equation}\label{eq:connected-grid-values}
 B_K=\sum_i a_i,\qquad
 \mathcal D_\gamma(U;M)=\widetilde{\mathcal D}_\gamma(U;M)
 =2\sum_i a_i.
\end{equation}
The set $K$ is compact and has measure zero, while $U$ is open,
path-connected, and has full symplectic volume. If
\[
 e_{\rm exh}(U;M)=\sup_{C\Subset U} e(C;M),
\]
where the supremum runs over compact sets, then $e_{\rm exh}(U;M)=+\infty$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:sharp-grid} and repeated use of
Theorem~\ref{thm:product-B} give $B_K=\sum_i a_i$. Theorem~\ref{thm:complement}
gives the upper bound $2\sum_i a_i$ for supported paths and hence for the
group. For each $i$, the signed two-rectangle test in
Theorem~\ref{thm:regular-grid-diameter} gives an autonomous $H_i$, zero
near $K_i$, with $\gamma(H_i)$ arbitrarily close to $2a_i$.
The split sum $H=\sum_i H_i\circ\operatorname{pr}_i$ is supported in $U$:
its support lies in the finite union of the compact slabs
\[
 \operatorname{pr}_i^{-1}(\supp H_i),
\]
and none of these slabs meets $K$. Formula~\eqref{eq:gamma-split} gives
$\gamma_M(H)=\sum_i\gamma(H_i)$. Lemma~\ref{lem:aspherical-descent}
identifies this with the group value. Let the errors tend to zero.

Each $K_i$ is a finite union of circles. Expanding the product expresses
$K$ as a finite union of $r$-dimensional coordinate tori in the
$2r$-dimensional manifold $M$, so it is compact and has measure zero.
Consequently $U$ is open and its symplectic volume is $\prod_i A_i$.
For connectivity, write $U$ as the union of slabs
\[
 V_{i,C}=C\times\prod_{j\ne i}\T^2,
\]
where $C$ runs over the open grid rectangles in factor $i$. Every slab
is path-connected. Slabs from different factors intersect, since their
restrictions concern different coordinates. Two slabs from the same
factor are joined through any slab from another factor. This uses
$r\ge2$, and proves that their union is path-connected despite the
disconnected surface complements.

By inner regularity of volume there is a compact $C\Subset U$ of volume
larger than half that of $M$. Every Hamiltonian diffeomorphism preserves
volume, so its image of $C$ must meet $C$. Thus $e(C;M)=+\infty$, which
proves the exhaustion-energy assertion and also nondisplaceability of
$U$.
\end{proof}

For fixed $A_i$, the diameters tend to zero as $\min_i q_i\to\infty$, while the complements remain connected and have full volume.

\begin{corollary}[Products of closed grids]\label{cor:general-product-grids}
In factor $i$, let $P_i,Q_i$ be nonempty proper closed subsets of $S^1$
whose complementary gaps all have length less than $1/2$, and put
\[
 K_i=(P_i\times S^1)\cup(S^1\times Q_i),\qquad
 b_i=A_i\delta(P_i)\delta(Q_i).
\]
Then $B_{\prod_iK_i}=\sum_i b_i$, and the ambient spectral diameter of
the complement is at most $2\sum_i b_i$. If in each factor two distinct
rectangles have areas arbitrarily close to $b_i$, equality holds. More
generally any choice of two distinct rectangles of areas $u_i,v_i$ in
each factor gives the lower bound $\sum_i(u_i+v_i)$.
\end{corollary}
\begin{proof}
The one-sided identity and upper bound follow from
Theorems~\ref{thm:sharp-grid}, \ref{thm:product-B}, and \ref{thm:complement}.
For the lower bounds take the signed tests of
Proposition~\ref{prop:two-cell-lower} in the chosen factor rectangles,
split them, and apply \eqref{eq:gamma-split} and endpoint descent as in
the preceding proof.
\end{proof}

\section{Capacity and periodic trajectories}
\label{sec:capacity-dynamics}

For an open set $U\subset M$, let $\mathcal H(U)$ consist of smooth
nonnegative autonomous functions compactly supported in $U$, whose
maximum and zero level sets both contain nonempty open subsets of $M$.
We call $H\in\mathcal H(U)$ \emph{slow relative to $M$} if its
flow has no nonconstant periodic orbit of period at most one which is
contractible in $M$. Define
\begin{equation}\label{eq:ambient-HZ}
 c_{HZ}^{\circ}(U;M)=\sup\{\max H:H\in\mathcal H(U)
 \text{ is slow relative to }M\}.
\end{equation}
This is the convention of \cite[Section~1]{UsherEnergy}. In particular,
intermediate critical values are allowed. Contractibility is tested in
$M$, not in $U$. A convention requiring just the two critical values
$0,\max H$ gives a smaller class of tests; we do not use that additional
restriction or assert equality with that restricted definition.

\begin{proposition}[Slow selector and the one-sided capacity bound]
\label{prop:slow-capacity}
For a smooth autonomous Hamiltonian $H$ on a closed manifold in the
Floer setting used here, suppose there is no nonconstant
ambient-contractible periodic orbit of period at most one. Then
\[
 c(1;H)=\min H,\qquad c^+(H)=\max H,\qquad
 \gamma_M(H)=\max H-\min H.
\]
Consequently, for every compact $K\subset M$,
\begin{equation}\label{eq:capacity-B}
 c_{HZ}^{\circ}(M\setminus K;M)\le B_K.
\end{equation}
\end{proposition}
\begin{proof}
Usher's Proposition~4.1 in \cite{UsherEnergy} states that his invariant
$\rho(H;1)$ equals $-\min H$ under precisely this orbit hypothesis.
Our cohomological convention has $c(1;H)=-\rho(H;1)$. There is no
flatness, Morse, or two-critical-value hypothesis in that proposition.
Those conditions occur in the intermediate Theorem~4.4: Theorem~4.5
then approximates an arbitrary slow Hamiltonian uniformly by slow flat
Morse functions, and stability proves Proposition~4.1. The approximation
need not preserve support, because it is used only to evaluate the
selector of the original supported function. Time reversal shows that
$-H$ is slow too, and $\bar H=-H$ for an autonomous function, proving
the other two identities. For the Novikov enlargement use the pure-integral-degree comparison
\cite[Proposition~2.4]{MSV}, applied to the ordinary unit, and then
smooth stability for degenerate Hamiltonians. Its coefficient scope is
every field containing $\Q$ by \cite[Remark~2.2]{MSV}. Equivalently,
ground-field extension of the rational calculation is checked by a linear
projection fixing $1$, coefficientwise in the finite Floer matrices,
which preserves every action cutoff. In the aspherical case this is
exactly Lemma~\ref{lem:aspherical-coefficients}. Finally every admissible test in
\eqref{eq:ambient-HZ} is among the nonnegative tests of
Theorem~\ref{thm:one-sided}; its selector equals its height. Taking
suprema proves \eqref{eq:capacity-B}.
\end{proof}

\begin{theorem}[Capacity of product-grid complements]
\label{thm:product-grid-capacity}
For the grids in Corollary~\ref{cor:general-product-grids},
\[
 c_{HZ}^{\circ}\left(M\setminus\prod_iK_i;M\right)
 =\sum_i A_i\delta(P_i)\delta(Q_i).
\]
In the regular case this is $\sum_i A_i/q_i^2$.
\end{theorem}
\begin{proof}
The upper bound is \eqref{eq:capacity-B} and
Corollary~\ref{cor:general-product-grids}. Fix $\varepsilon>0$.
In factor $i$ choose a rectangle of area greater than $b_i-\varepsilon/r$.
Lemma~\ref{lem:slow-rectangle} gives a nonnegative slow bump $G_i$,
compactly supported in that rectangle, with maximum arbitrarily close
to its area and attained on an open plateau. The split sum
$G=\sum_iG_i\circ\operatorname{pr}_i$ is nonnegative and supported in
the complement of $\prod_iK_i$, by the compact-slab argument above.
The product of the maximum plateaus is an open maximum plateau; the
product of neighborhoods where the $G_i$ vanish is an open zero plateau.
Its maximum is $\sum_i\max G_i$.

If a periodic orbit of the split flow has period $T\le1$ and is
contractible in $M$, its projection to every factor is contractible and
$T$-periodic. Slowness makes every projection constant, hence the whole
orbit constant. Thus $G$ is admissible. Its intermediate critical values
are permitted by \eqref{eq:ambient-HZ}; ignoring them would invalidate
this argument for a different convention. Let all errors tend to zero.
\end{proof}

A test supported in these complements cannot have height greater than
the displayed constant and simultaneously avoid all nonconstant
ambient-contractible periodic trajectories of period at most one.
The following form of almost existence makes the consequence for
regular energy levels precise.

\begin{corollary}[Almost existence in compact regular families]
\label{cor:almost-existence}
Suppose $B_{M\setminus U}<\infty$. Let $S$ be a compact connected
orientable smooth hypersurface and let
$\psi:S\times(a,b)\to V\subset U$ be a smooth thickening with
$\overline V\Subset U$. Then, for almost every $s\in(a,b)$, the
hypersurface $S_s=\psi(S\times\{s\})$ carries a closed characteristic
contractible in $M$. In particular, if a smooth Hamiltonian has this
family as regular energy levels, its flow has a nonconstant
ambient-contractible periodic orbit on almost every level in the family.
\end{corollary}
\begin{proof}
Take $\Gamma$ to be the kernel of $\pi_1(S)\to\pi_1(M)$, using the
thickening to identify the fundamental groups of all its slices and of
$V$. Then the $\Gamma$-sensitive capacity of $V$ is at most
$c_{HZ}^{\circ}(U;M)\le B_{M\setminus U}$. To check conventions,
Macarini--Schlenk use functions equal to their maximum outside a compact
set and zero on an open set; replacing their function $F$ by
$\max F-F$ gives precisely our compactly supported nonnegative tests,
with the same height and the same orbit periods and contractibility.
Apply \cite[Theorem~2]{MacSchlenk}. This gives closed characteristics in
$\Gamma$, hence contractible in $M$. On a regular energy hypersurface
the Hamiltonian vector field spans its characteristic line field and is
nonzero, so such a closed characteristic is a periodic trajectory after
parametrization by Hamiltonian time. There is no uniform period bound
in this assertion, and no assertion for every individual regular level.
\end{proof}

\begin{proposition}[An essential annulus forces unboundedness]
\label{prop:essential-annulus-unbounded}
Let $M$ be a closed oriented surface of positive genus. If an open set
$U\subset M$ contains an embedded annulus whose core circle is essential
in $M$, then
\[
 c_{HZ}^{\circ}(U;M)=B_{M\setminus U}
 =\mathcal D_\gamma(U;M)
 =\widetilde{\mathcal D}_\gamma(U;M)=+\infty.
\]
\end{proposition}
\begin{proof}
Shrink the annulus if necessary and choose area coordinates
$(p,q)\in(-d,d)\times S^1$, with symplectic form $dp\wedge dq$.
An essential simple closed curve in a positive-genus surface represents
an element of infinite order in its fundamental group. Thus the annulus
inclusion is injective on $\pi_1$. For any height $h>0$, choose a smooth
function $f_h(p)$, compactly supported in $(-d,d)$, with $0\le f_h\le h$ and equal
to $h$ on an interval. Extend $H_h(p,q)=f_h(p)$ by zero. Its nonconstant
periodic trajectories have constant $p$ and wind a nonzero integer
number of times around the core, so none is contractible in $M$.
The function is therefore slow relative to $M$, regardless of the
size of $f'_h$. Its maximum and zero plateaus are nonempty.
The capacity is infinite. Proposition~\ref{prop:slow-capacity} gives
$\gamma_M(H_h)=h$ and $c^+(H_h)=h$, and
Lemma~\ref{lem:aspherical-descent} identifies the path and group norm
values. Let $h\to\infty$ and use Theorem~\ref{thm:one-sided}.
\end{proof}

\begin{example}[Bounded group norm does not imply reduced injectivity]
\label{ex:bounded-group-noninjective}
Let $M=S^2$ have area $A$, and let $K$ be a nonempty compact set contained
in a sufficiently small displaceable disc. The displaceable-support
vanishing theorem \cite[Theorem~2.16(2)]{MSV} gives $r_K^{\red}=0$, so
$B_K=+\infty$ by Theorem~\ref{thm:trace-bound}. Nevertheless the entire
ambient Hamiltonian group has bounded spectral norm. Specifically,
\cite[Theorem~2(1), Remark~25]{Kawamoto} gives
$\gamma_{S^2}(\phi)\le A/2$ for all $\phi\in\Ham(S^2)$, over any ground
field. The rationality constant there is the positive generator of
$\omega(\pi_2(S^2))=A\Z$, and the group norm is explicitly the infimum
of path values over generators. The pure-degree comparison \cite[Proposition~2.4]{MSV}, applied to the
ordinary unit, preserves these spectral numbers in our universal-field
convention. Thus
$\mathcal D_\gamma(S^2\setminus K;S^2)\le A/2$, while reduced
restriction is not injective. This is a group statement: a group bound
alone does not supply a bound for all supported paths.
\end{example}

\section{Limits of compact sets and symplectic homeomorphisms}
\label{sec:hausdorff}

Fix any metric on the compact manifold $M$ compatible with its topology.
The following statement is one-sided; it does not assert continuity of
supported cohomology or upper bounds in a whole Hausdorff neighborhood.

\begin{theorem}[Hausdorff lower semicontinuity]\label{thm:hausdorff-B}
If nonempty compact subsets $K_j$ converge to $K$ in Hausdorff distance,
then
\[
 B_K\le\liminf_{j\to\infty}B_{K_j}.
\]
\end{theorem}
\begin{proof}
Let $L_m=\{x:d(x,K)\le1/m\}$. These are compact neighborhoods decreasing
to $K$. For each fixed $m$, Hausdorff convergence gives $K_j\subset L_m$
for all sufficiently large $j$. Support monotonicity gives
$B_{K_j}\ge B_{L_m}$ for those $j$. Hence
$\liminf_jB_{K_j}\ge B_{L_m}$ for every $m$. Take the supremum in $m$
and use \cref{thm:decreasing-B}. The argument includes an infinite limit.
\end{proof}

\begin{theorem}[Transport by symplectic homeomorphisms]\label{thm:homeomorphism-B}
Let $h:M\to M$ be a homeomorphism admitting symplectomorphisms $h_j$
such that $h_j\to h$ and $h_j^{-1}\to h^{-1}$ uniformly. Then every
compact $K\subset M$ satisfies
\[
 B_{h(K)}=B_K.
\]
\end{theorem}
\begin{proof}
The assertion for the empty set is immediate. Otherwise uniform
convergence implies Hausdorff convergence $h_j(K)\to h(K)$.
Smooth naturality preserves the trace as well as the spectral values,
so $B_{h_j(K)}=B_K$. The preceding theorem gives $B_{h(K)}\le B_K$.
Apply the same argument to $h_j^{-1}$ and the compact set $h(K)$ to
obtain the reverse inequality.
\end{proof}

This proof uses no global $C^0$ continuity theorem for the spectral norm
and constructs no homeomorphism-induced map on the full supported
complex. It establishes an equality of numerical bounds.

For example, a continuous real-valued periodic function $f$ defines
\[
 h_f(p,q)=(p,q+f(p))\quad\text{on }\mathbb T^2.
\]
Periodic smooth convolutions $f_j$ converge uniformly to $f$.
The maps $h_{f_j}$ preserve $dp\wedge dq$, and their inverses are
$h_{-f_j}$, which converge uniformly to $h_{-f}$. Thus every computed
grid constant $B_K$ is unchanged on the generally nonsmooth grid
$h_f(K)$. The same holds for products of these shears. In particular,
all the corresponding upper bounds for arbitrary smooth
time-dependent Hamiltonians supported outside the transported grid
remain valid by \cref{thm:complement}. An equality for the entire
group diameter is not inferred from nonsmooth conjugacy: such
conjugacy does not necessarily take smooth Hamiltonian diffeomorphisms
to smooth Hamiltonian diffeomorphisms.

\section{Additional uniform trace criteria}
\label{sec:certificates}

\subsection{Summable losses on the ambient image}

The next criterion reduces a limiting estimate to quantitative information on finitely many ambient directions. It does not require controlling every class in supported cohomology.

\begin{criterion}[Summable restriction loss]\label{crit:summable-loss}
Let $K_j\searrow K$, assume $B_{K_1}<\infty$, and suppose there are $\delta_j\ge0$ with $\sum_j\delta_j<\infty$ such that, for all $a\in A$,
\begin{equation}\label{eq:summable-loss}
 \sigma_{K_{j+1}}(r_{K_{j+1}}^{\red}a)
 \le\sigma_{K_j}(r_{K_j}^{\red}a)+\delta_j.
\end{equation}
Then
\[
 B_K\le B_{K_1}+\sum_j\delta_j.
\]
A sufficient condition for \eqref{eq:summable-loss} is a left inverse, on the ambient images, to the restriction from $K_j$ to $K_{j+1}$, with filtration loss at most $\delta_j$.
\end{criterion}
\begin{proof}
Iteration of \eqref{eq:summable-loss} and the trace-one supremum give $B_{K_m}\le B_{K_1}+\sum_{j<m}\delta_j$. Apply \cref{thm:decreasing-B}. If $L_j$ is the stated left inverse, then
\[
 \sigma_{K_j}(r_{K_j}^{\red}a)
 =\sigma_{K_j}(L_jr_{K_{j+1}}^{\red}a)
 \ge\sigma_{K_{j+1}}(r_{K_{j+1}}^{\red}a)-\delta_j,
\]
which is the required inequality.
\end{proof}

The left inverse in this criterion is only a map of finite-dimensional normed ambient images; it is not required to extend to the whole supported group.
Its existence with a summable loss is a geometric estimate to verify, not a formal consequence of restriction.

\subsection{A bounded trace cocycle}

Fix an acceleration telescope $T$ for $K$.
In the parity grading the quantum trace has degree zero.
The same statement in an integral grading places the target field in the appropriate trace degree.

\begin{criterion}[Compatible trace certificate]\label{crit:trace-cocycle}
Suppose there are cochain maps $\tau_i:C_i\to\Lambda$ inducing the quantum trace on $\HF(H_i;\Lambda)$, and degree-$-1$ maps $\eta_i:C_i\to\Lambda$, such that
\begin{equation}\label{eq:trace-homotopy}
 \tau_{i+1}f_i-\tau_i=\eta_i d_i.
\end{equation}
Suppose a single $B$ satisfies
\begin{equation}\label{eq:trace-bound-chain}
 \nu(\tau_i x)\ge v(x)-B,\qquad
 \nu(\eta_i x)\ge v(x)-B
\end{equation}
for all $i$ and $x$. Then $B_K\le B$.
\end{criterion}
\begin{proof}
For $(a,b)\in T$, define
\begin{equation}\label{eq:trace-on-telescope}
 \tau(a,b)=\sum_i\big(\tau_i(a_i)+\eta_i(b_i)\big).
\end{equation}
Both sums converge because the coordinates form a $c_0$ family and the losses in \eqref{eq:trace-bound-chain} are uniform.
The functional has loss at most $B$.
Using \eqref{eq:telescope-differential}, its value on a differential is
\[
 \sum_i\big((\tau_{i+1}f_i-\tau_i)(b_i)-\eta_i d_i(b_i)\big)=0.
\]
Thus it is a continuous cocycle and vanishes on the closure of the boundaries.
It induces the quantum trace on every ambient image.
For a trace-one class and any of its representatives $z$ in $T$, $\tau(z)=1$, so $v(z)\le B$.
Taking the supremum over representatives and then over trace-one classes proves the claim.
\end{proof}

This criterion requires a uniformly bounded trace and its compatibility homotopies, not uniformly bounded primitives for all boundaries.
Conversely, \cref{thm:trace-bound} only gives a bounded functional on the finite-dimensional ambient image.
We do not use a non-Archimedean Hahn--Banach theorem to extend that functional to the whole telescope.

\subsection{A finite Reeb-orbit criterion}
\label{subsec:finite-reeb-skeleton}

For an SH-full skeleton, full restriction to a Liouville neighborhood preserves the volume class.
To control its reduced image uniformly, we estimate the actions of the relevant orbits as the neighborhood shrinks.
We use the separation of upper and lower orbits in \cite[Section~3]{SunHeavy}.

Here is the index convention. For an ambient-contractible Reeb orbit
$\gamma$ on a contact-type hypersurface, stabilize its linearized flow
on $\xi=\ker\alpha$ by the maps
$Z_{\gamma(0)}\mapsto Z_{\gamma(t)}$ and
$R_{\gamma(0)}\mapsto R_{\gamma(t)}$ on the radial/Reeb plane. In a
trivialization of $TM$ induced by an ambient cap, take the
Robbin--Salamon index of this symplectic path and denote it by
$\mu_{\rm amb}(\gamma)$. This definition retains the turning of the
moving radial frame; in dimension two one must not replace it by the
index of the zero-dimensional contact distribution. When
$c_1|_{\pi_2(M)}=0$, the index is cap-independent. Reversing the flow
and cap reverses its sign. It takes values in $\frac12\Z$, which
suffices for the finite-window argument below.

\begin{theorem}[Uniform bound from finitely many capped Reeb orbits]
\label{thm:finite-reeb-skeleton}
Let $M^{2n}$ be closed and connected, with
$\omega|_{\pi_2(M)}=c_1(TM)|_{\pi_2(M)}=0$.
Let $(W,\lambda)\subset M$ be an embedded Liouville domain, with
Liouville vector field $Z$ and nondegenerate contact form
$\alpha=\lambda|_{\partial W}$. Put
\[
 W_r=\phi_Z^{\log r}(W)\quad(0<r\le1),\qquad
 K=\bigcap_{0<r\le1}W_r.
\]
Use the fixed characteristic-zero ground field $\kk$. Assume the following two conditions.
\begin{enumerate}
\item Every compact $S\subset M\setminus K$ is SH-invisible over
$\Lambda$, meaning $\SH_M^*(S;\Lambda)=0$ in full cohomology
of the degreewise completed theory.
\item For each value of $\mu_{\rm amb}$, the periods of
ambient-contractible Reeb orbits of $\alpha$ with that index are
bounded above.
\end{enumerate}
Let $\mathcal R_*$ be the set, modulo time translation and including
covers, of all ambient-contractible Reeb orbits with
$|\mu_{\rm amb}|\le n+2$. This is a finite set. For each
$\gamma\in\mathcal R_*$ let $P_\gamma$ be its period and let
$A_\gamma=\int_{u_\gamma}\omega$ for an ambient cap. Define
\[
 C_W=\max\bigl(\{0\}\cup
 \{|A_\gamma|+P_\gamma:\gamma\in\mathcal R_*\}\bigr).
\]
Then
\[
 c_{W_r}([\vol])\le C_W\quad(0<r\le1),\qquad B_K\le C_W.
\]
Consequently ambient restriction to reduced supported cohomology of
$K$ is injective and
$\widetilde{\mathcal D}_\gamma(M\setminus K;M)\le2C_W$.
\end{theorem}
\begin{proof}
We give the orbit estimates and the marked-class argument separately.
Asphericity makes both the cap areas and the indices independent of
all cap choices.

The index hypothesis bounds periods in the finite half-integer window
$[-n-2,n+2]$. Nondegeneracy and compactness of the contact manifold imply
that only finitely many closed orbits, including covers, have period
below a fixed bound: a hypothetical accumulating sequence has a
periodic limit, contradicting transverse nondegeneracy and local
isolation modulo time translation. Periods also have a positive lower
bound on a compact nonsingular flow. This proves finiteness of
$\mathcal R_*$.

The negative Liouville flow identifies
$W\setminus K$ with $(0,1]\times\partial W$, with symplectic form
$d(s\alpha)$. Extend the collar slightly outward, keeping $s<2$.
Transporting a cap at $s=1$ to level $s$ changes its area by
$(s-1)P_\gamma$; reversing the loop reverses both oriented areas.
Therefore for $\gamma\in\mathcal R_*$ every such transported cap satisfies
\begin{equation}\label{eq:reeb-cap-bound}
 \left|\int u_{\gamma,s}^*\omega\right|
 \le |A_\gamma|+|s-1|P_\gamma\le C_W
 \qquad(0<s<2).
\end{equation}
This is the part of the estimate which is uniform as the neighborhoods
shrink.

Fix $r>0$. Choose $\delta_r>0$ so that
$[r-\delta_r,r+3\delta_r]$ lies in the collar and in $(0,2)$.
Take $\eta_i\downarrow0$ with
$\eta_{i+1}<\eta_i/4$, and increasing slopes
$\lambda_i\to\infty$ outside the Reeb period spectrum.
Construct radial accelerating Hamiltonians as follows. All their
values on $W_r$ lie in $[-\eta_i,-\eta_i/4]$.
Immediately below $s=r$ a convex transition raises the slope from
zero to $\lambda_i$ in a width at most
$\eta_i/(4\lambda_i)$. Its total height can thus be kept inside that
negative range. Immediately outside $r$ keep slope $\lambda_i$ for
length $\delta_r$, then use a concave transition to a constant
plateau before $r+2\delta_r$. On this exterior collar the formula is
\[
 f_i(s)=f_i(r)+\lambda_i q_r(s),
\]
where the same smooth nonnegative increasing function $q_r$ is used
at every stage, is linear with slope one just after $r$, and is
constant after the outer transition. The inner transition is made
linear near $r$, so all derivatives match there. Outside the radial
transitions use arbitrarily small Morse functions on the two constant
regions. Extend them through the initially flat collar portions and
cut them off only where the radial derivative is positive and below
the least Reeb period. There the cutoffs can be small enough to leave
no new periodic orbits. Thus no flat unperturbed collar remains. On
$W_r$ their values remain in the prescribed interval.
We call the orbits on the convex transition and the inner Morse region \emph{lower} orbits, and those on the concave transition and the outer Morse region \emph{upper} orbits.
The outer perturbation can be taken small enough that every upper orbit has Hamiltonian value at least $\lambda_i\delta_r-\eta_i$.

These profiles can be chosen strictly increasing in $i$. On $W_r$
their entire value ranges are disjoint and ordered. Outside it,
$f_i(r)$ and $\lambda_i$ both increase and $q_r\ge0$; the exterior
Morse perturbations can be made small enough to preserve this order.
They tend to zero on $W_r$ and to infinity at every point outside
$W_r$. The shrinking width of the inner transition ensures the latter
claim also arbitrarily close to $\partial W_r$.

At each Reeb period in a radial transition choose nonzero second
derivative. The corresponding Hamiltonian orbit is transversally
nondegenerate. The local time-dependent perturbation of
\cite[Proposition 2.6]{SunIndex} splits each orbit circle into two
nondegenerate orbits. At a fixed stage there are only finitely many
such circles. Hence perturbations can be chosen with action errors
$\epsilon_i\to0$, and small enough to preserve the strict monotonicity
between consecutive stages. Indeed, each consecutive difference has
a positive minimum on compact $M$. Small Morse perturbations in the
constant regions produce only constant orbits. Smooth joins where the
slope is outside the Reeb spectrum introduce no additional orbits.
We obtain nondegenerate monotone acceleration data $H_i$ for $W_r$.

With our Hamiltonian convention,
$X_{f(s)}=-f'(s)R_\alpha$. Thus the nonconstant Hamiltonian orbits use
the reversed Reeb flow. In the stabilized ambient trivialization, the
radial derivative adds a two-dimensional shear of
Robbin--Salamon index of absolute value at most $1/2$; the local
perturbation changes the index by at most one. This is the radial
index comparison of \cite[Lemma 2.7]{SunIndex}, with the reversed-flow
sign made explicit. A perturbed degree-$2n$ orbit has Hamiltonian
index $n$, so its Reeb orbit lies in the conservative window
$|\mu_{\rm amb}|\le n+2$. Estimate \eqref{eq:reeb-cap-bound} therefore
applies to every nonconstant orbit needed below. Constant orbits have
trivial caps. We obtain, for degree $2n$,
\begin{align}
 a_{H_i}(\gamma)&\le C_W+\epsilon_i
 &&\text{for lower orbits},\label{eq:reeb-lower}\\
 a_{H_i}(\gamma)&\ge
 \lambda_i\delta_r-\eta_i-C_W-\epsilon_i\longrightarrow\infty
 &&\text{for upper orbits}.\label{eq:reeb-upper}
\end{align}
The rate in \eqref{eq:reeb-upper} may depend on $r$; the constant in
\eqref{eq:reeb-lower} does not.

We next check full survival with the canonical map. Choose
$0<r'<r$ and set $E=M\setminus\Int W_{r'}$. The compact domains
$W_r,E$ cover $M$ and have disjoint boundaries. Both $E$ and
$W_r\cap E$ are compact and disjoint from $K$, so the first hypothesis
makes them invisible. The finite Mayer--Vietoris sequence gives an
isomorphism
\[
 r_{W_r}:\QH(M;\Lambda)\longrightarrow\SH_M(W_r;\Lambda).
\]
This is the canonical restriction: the degree-preserving arrows of
\cite[Theorem 4.3.5]{VarolgunesMV} are explicitly restriction maps,
up to the harmless sign in the second component. In particular the
marked volume class survives. No inverse of an unmarked neck
isomorphism is used.

Suppose now that $c_{W_r}([\vol])>C_W$ and choose
$C_W<L<c_{W_r}([\vol])$. By the scalar envelope, some finite stage has
a PSS representative of valuation at least $L$.
After continuation farther along the ray we may assume that all
subsequent errors in \eqref{eq:reeb-lower} are less than $L-C_W$.
Continuation does not decrease the representative's valuation.

At a finite stage, the ordinary contractible Floer complex $D_i$ is
finite-dimensional over $\kk$.
Asphericity gives a single action $a_{H_i}(\gamma)$ for each contractible orbit.
The ordinary differential, continuation and PSS maps have ground-field coefficients.
The change to the energy-weighted basis is
The exact action gauge is
\[
 J_i:D_i\otimes_\kk\Lambda\longrightarrow\CF(H_i;\Lambda),
 \qquad J_i(\gamma)=T^{a_{H_i}(\gamma)}\gamma.
\]
It intertwines these differentials and continuation maps. Undo $J_i$
on the chosen representative and apply coefficientwise the projection
$\pi_0:\Lambda\to\kk$ to the exponent-zero term. Applying the same
projection to a primitive of its difference from a fixed ground-field
PSS cycle shows that the resulting ordinary cycle $z_i$ represents
exactly $\PSS([\vol])$. If an orbit survives this projection, its coefficient in the unweighted basis
coefficient $a_\gamma$ has $\nu(a_\gamma)\le0$. Thus
\[
 a_{H_i}(\gamma)\ge L-\nu(a_\gamma)\ge L.
\]
The projection has lost no minimum action. It is used only at a finite
stage; no continuity assertion about $\pi_0$ on a completed telescope
is needed.

The cycle $z_i$ has only upper-orbit terms by
\eqref{eq:reeb-lower}. Let $z_j$ be its successive ordinary monotone
continuations. Actions do not decrease under these continuations, so
all $z_j$ still have only upper-orbit terms. Equation
\eqref{eq:reeb-upper} now gives $v(J_jz_j)\to\infty$.
In the telescope differential $d(a,b)=(da+(s-\id)b,-db)$ put $a=0$
and, starting at stage $i$, put $b_j=-J_jz_j$ in the shifted summands.
These entries form a $c_0$ element. Its differential equals the original
finite-stage cycle: $-b_i=J_iz_i$, all subsequent differences
$f_{j-1}b_{j-1}-b_j$ vanish, and $db_j=0$.
This makes the marked full volume class exact, contradicting its
survival. Hence $c_{W_r}([\vol])\le C_W$.

Finally, graded volume reduction gives $B_{W_r}=c_{W_r}([\vol])$.
Apply \cref{thm:decreasing-B} to any cofinal sequence $r\downarrow0$
to obtain $B_K\le C_W$. Reduced injectivity and the supported path
bound follow from \cref{thm:trace-bound,thm:complement}.
\end{proof}

The period and area terms in $C_W$ depend on the contact form.
Tonkonog and Varolgunes construct index-bounded Liouville structures and SH-full skeleta in the setting of Giroux divisors \cite[Proposition~1.20 and Theorem~1.24]{TV}.
Applying the criterion to such a model also requires ambient asphericity and a comparison of the grading conventions.

\subsection{Smooth divisors}
\label{subsec:sun-skeleton}

The smooth-divisor case supplies a geometric bound without estimating
filling norms of an infinite telescope. The input is stronger than the
stated superheaviness conclusion in \cite{SunSpectral}: its proof preserves
an unhomogenized unit selector while the radial slope tends to infinity.
We record the quantitative consequence over the rational ground field,
as used in that source.

\begin{corollary}[Smooth-divisor consequence of Sun's proof]
\label{cor:sun-skeleton}
Let $(M^{2n},\omega)$ be closed and integral, and assume
\[
 c_1(TM)(A)<0\quad\Longrightarrow\quad\omega(A)>0
 \qquad(A\in\pi_2(M)).
\]
Let $Y\subset M$ be a smooth symplectic hypersurface Poincar\'e dual to
$k[\omega]$, where $k$ is a positive integer, and let $L_Y$ be a
Biran--Giroux skeleton for the disk-bundle decomposition associated to
$Y$. With rational ground coefficients,
\[
 B_{L_Y}\le \frac{10n+1}{k},\qquad
 \widetilde{\mathcal D}_\gamma(M\setminus L_Y;M)
 \le \frac{2(10n+1)}{k}.
\]
In particular, the ambient restriction to reduced supported cohomology
of $L_Y$ is injective. These constants are convenient bounds, with no
claim of sharpness.
\end{corollary}
\begin{proof}
The ordinary unit selector in the source agrees with our universal-field
selector by \cite[Proposition~2.4]{MSV}; only this pure-degree class
is used. First suppose $k=1$. Use Sun's disk-bundle coordinate $R\in[0,1)$ on
$M\setminus L_Y$, extended continuously with value $1$ on $L_Y$.
For $0<b<1$ and $0<\epsilon<b$, the proof of
\cite[Theorem 1.11, Section 5]{SunSpectral} chooses a negative reference
function $F$, linear of slope in $(10n,10n+1)$ on
$R<b-\epsilon/2$, increasing and concave in the remaining radial
region $R<b$, and a small negative Morse function outside that region.
The exterior values and the subsequent time-dependent perturbations
can be chosen arbitrarily small. Since the radial derivative never
exceeds $10n+1$ and $b<1$, for every $\eta>0$ this construction has
\[
 \min_{t,x}F_t^*(x)\ge -(10n+1)-\eta,
 \qquad c(1;F^*)\ge -(10n+1)-\eta.
\]
The second inequality is smooth spectral stability.

The same proof constructs negative functions $Q_j$ with increasing
radial slopes, unchanged outside $R<b-\epsilon/2$, such that
\[
 c(1;Q_j)=c(1;F^*),\qquad
 Q_j\longrightarrow-\infty
 \ \text{uniformly on compact subsets of }\{R<b-\epsilon\}.
\]
Here one may either retain arbitrarily small compatible perturbations
or pass to their smooth-selector limits. The equality, rather than
only an equality of homogenizations, is the point of Sun's
index/action separation and spectral-continuity argument. Its
perturbation sizes can depend on $b,\epsilon,j$; the displayed lower
bound on the reference selector does not.

Let $G\ge0$ be smooth, autonomous, and compactly supported in
$M\setminus L_Y$. Its support lies in $\{R\le a\}$ for some $a<1$.
Choose $a<b-\epsilon<b<1$. Negativity outside this support and the
uniform convergence on it imply $Q_j\le-G$ for large $j$.
Monotonicity therefore gives
\[
 c(1;-G)\ge c(1;Q_j)\ge -(10n+1)-\eta.
\]
Let $\eta\downarrow0$ and use \cref{thm:one-sided}. This proves the
first bound for $k=1$, uniformly over all such supports, including
supports approaching the skeleton.

For general $k$, apply the normalized argument to $\omega'=k\omega$.
Then $Y$ represents $[\omega']$, and scaling the disk-bundle form
preserves the chosen skeleton. The Hamiltonians $H$ for $\omega$ and
$kH$ for $\omega'$ have the same flow and Floer equation. Their
energies and actions differ by the factor $k$; applying
$T^a\mapsto T^{ka}$ to the Novikov coefficients consequently gives
\[
 c_{\omega'}(1;kH)=k\,c_\omega(1;H).
\]
Applying the preceding supported-selector bound to $kG$, and then
\cref{thm:one-sided}, gives $B_{L_Y}\le(10n+1)/k$.
The remaining conclusions follow from
\cref{thm:trace-bound,thm:complement}.
\end{proof}

This estimate uses the disk bundle of a smooth divisor.
For a divisor with normal crossings, one would need a replacement for that model or separate control of the indices and ambient capping areas in \cref{thm:finite-reeb-skeleton}.

\appendix
\section{Finite-dimensional filtered algebra}
\label{sec:appendix}

\subsection{Finite-dimensional non-Archimedean norm equivalence}

\begin{lemma}[Attainment in a standard finite-rank complex]\label{lem:finite-rank-attainment}
Let $C$ be a finite-dimensional complex over the universal Novikov field with a valuation given by a finite minimum of coefficient valuations plus real generator weights.
Every full cohomology class has a representative attaining its spectral valuation.
This assertion concerns representatives, not realization by an unrecapped geometric orbit.
\end{lemma}
This is a special universal-field form of the attainment phenomenon in \cite[Theorem 1.4]{UsherSpectral}; the following elementary proof suffices for the specified norm.
\begin{proof}
The universal value group is $\mathbb R$, so rescaling each generator converts the norm into the maximum-coordinate norm on $\Lambda^N$.
We show that for each linear subspace $B$ there is a contractive linear projection $P$ with $\ker P=B$ and $x-Px\in B$.

Choose a nonzero $b\in B$, select a coordinate of maximal absolute value, and normalize that coordinate to one.
The resulting $b$ has norm one.
Eliminating this coordinate by $x\mapsto x-x_jb$ is contractive.
It reduces the dimension of the remaining part of $B$ by one and leaves the eliminated coordinate zero.
Iterate, each time choosing a maximal coordinate of a nonzero vector in the remaining subspace.
The process ends after $\dim B$ steps.
The composite $P$ is contractive, annihilates $B$, and changes every vector by an element of $B$.
Since $P(x+b)=Px$,
\[
 \|Px\|\le\|x+b\|\qquad(b\in B).
\]
Thus $Px$ realizes the minimum norm in its coset. Apply this with $B=\im d^{q-1}$ and $x$ a cycle; subtracting a boundary preserves the cycle equation.
\end{proof}

This proof uses the special finite-coordinate norm and the universal value group.
The general norm-equivalence statement below needs neither an orthogonal basis nor attainment.
Spectrality in the geometric capped-orbit spectrum requires the coefficient convention in the smooth spectrality theorem.
For example, over the universal field, $c(T^r1;0)=r$ for every real $r$.
On a symplectically aspherical manifold the action of every capped constant orbit of the zero Hamiltonian is zero.
Thus a geometric spectrality assertion for arbitrary universal coefficients without the corresponding coefficient shifts is false.
No orbit spectrum is assigned to a nonsmooth Hamiltonian.

\begin{lemma}\label{lem:finite-dimensional-norm}
Let $V$ be finite-dimensional over a complete non-Archimedean valued field.
Every non-Archimedean norm on $V$ is equivalent to the maximum-coordinate norm in any basis.
In particular, $V$ is complete, every finite-dimensional subspace of a normed space is closed, and every linear functional on $V$ is bounded.
\end{lemma}
\begin{proof}
The upper comparison with the maximum-coordinate norm follows from the triangle inequality.
For the lower comparison use induction on the dimension.
Suppose it holds on a codimension-one subspace $W$ and choose $v\notin W$.
The induction hypothesis makes $W$ complete, hence closed in $V$ with its given norm.
Thus
\[
 d=\inf_{w\in W}\|v-w\|>0.
\]
Indeed, the complement of a closed set contains a ball around $v$. For $x=w+av$ with $a\ne0$, homogeneity gives $\|x\|\ge |a|d$. Also
\[
 \|w\|\le\max\{\|x\|,|a|\|v\|\}
 \le\max\{1,\|v\|/d\}\|x\|.
\]
Combine the last inequality with the lower norm comparison on $W$ and the bound for $|a|$.
This proves the lower comparison on $V$; the case $a=0$ is the induction hypothesis.
Completeness and closedness follow from equivalence with a finite product of complete fields.
A linear functional is bounded in coordinates, hence in the given norm.
No orthogonal basis or extension theorem for functionals is required.
\end{proof}

\end{document}